\documentclass[11pt]{article}
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]
\hypersetup{pdftitle={Ropelength Bounds for Smooth and Polygonal Knots},pdfauthor={Kerem Kat}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sepcyc}{\operatorname{sep}_{\mathrm{cyc}}}
\newcommand{\TC}{\operatorname{TC}}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\Len}{\operatorname{Len}}
\newcommand{\model}{\mathcal{B}}
\newcommand{\Nstar}{N_{\!*}}
\newcommand{\CDDS}{C_{\mathrm{DDS}}}

\title{Ropelength Bounds for Smooth and Polygonal Knots}
\author{Kerem Kat\\[2pt]
 \small Independent Researcher\\
 \small\texttt{keremkat@gmail.com}\\
 \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID 0009-0005-5871-5185}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Every nontrivial $C^{1,1}$ knot has ropelength greater than
$5\pi+0.300$ in tube-diameter units. This improves the published
bound of $15.66$ due to Denne, Diao and Sullivan. Schoen reports
a stronger bound of $16.260609$ in a computer-assisted preprint.
Our proof can be checked by hand and also applies to polygons.
If edges at cyclic separation at
least $m\ge3$ have distance at least $D$ and each exterior turn is
at most $\pi/(2(m-1))$, the length of a knotted polygon exceeds
$(5\pi+0.300)D$. Five radial projections force a total angular
travel of $5\pi$. Two arcs would come too close if both took the
shortest routes, which forces the additional length. Only three
changes of centre are needed, yielding a stronger bound at fixed
edge count.

With clearance one at edge separation four and vertex separation
three, the minimum vertex count for equilateral trefoils is 36 or 37
for every edge length in $[0.45411,0.46353]$ and turn cap in
$[29.985^\circ,30^\circ]$. We certify a rational trefoil by exact
computation and prove that its edges can be made equal. For a
related variable-length benchmark, a smooth trefoil lower bound
of $16.3671$, within $0.03\%$ of the numerical value $16.3715$,
would imply optimality of 37.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents
\clearpage
\section{Introduction}

How much length does a knot need to keep distant strands apart?
For a smooth knot the diameter of an embedded normal tube supplies
a natural scale. At a polygonal corner there is no unique normal
plane. We show that an index separation rule for edges together
with a turn bound gives enough local control for the same argument
to work at the full clearance scale.

\subsection{Length bounds}
For a regular embedded $C^{1,1}$ closed curve $K$ in $\RR^3$, write
$\tau(K)$ for the supremal diameter of its embedded normal tubes.
This equals twice the infimum of the circumradii of triples of
distinct points on $K$, the thickness convention of Denne, Diao
and Sullivan (DDS) \cite[\S1]{DDS2006}. Indeed, Cantarella, Kusner
and Sullivan identify the infimal radius with the normal injectivity
radius \cite[Lemma~2]{CKS2002}.

\begin{theorem}[Smooth ropelength]\label{thm:smooth}
Every such nontrivial knot with $\tau(K)>0$ satisfies
\[
  \frac{\Len(K)}{\tau(K)}>5\pi+0.300>16.
\]
\end{theorem}

The bound $5\pi+0.300\simeq16.008$ improves the published
$15.66$ of DDS \cite[Corollary~9.7]{DDS2006}. Schoen claims
$16.260609\ldots$ using an interval cover with six global parameters
\cite[Theorem~1.1 and \S\S6--10]{SchoenUniversal}. Our proof adapts
the trisecant construction of \cite[\S14]{SchoenUniversal} and
reduces the estimates to inequalities that can be checked by hand.
None of our unconditional results requires the computer-assisted
bounds in \cite{SchoenUniversal,SchoenTightest}.

Number the vertices $v_i$ and closed edges $e_i=[v_i,v_{i+1}]$ of
an $N$-gon cyclically. The separation of indices $i,j$ is
$\sepcyc(i,j;N)=\min_{k\in\mathbb Z}|i-j+kN|$.
A clearance $D$ at separation $m$ means that the distance between
the \emph{entire} segments $e_i,e_j$ is at least $D$ whenever
$\sepcyc(i,j;N)\ge m$.

\begin{theorem}[Universal length bound]\label{thm:universal}
Let $P$ be an embedded nontrivial closed polygon in $\RR^3$ with
positive edge lengths, exterior turns at most $\theta_{\max}>0$,
and clearance $D>0$ at separation $m$. If $m\ge3$ is an integer and
$(m-1)\theta_{\max}\le\pi/2$, then
\[
  L:=\Len(P)/D>5\pi+0.300>16 .
\]
\end{theorem}

\begin{theorem}[Finite-edge bound]\label{thm:finite}
Under the hypotheses of Theorem~\ref{thm:universal}, put
$S_0=5\pi+0.300$ and $n=\max\{N+3,35\}$. Then
\[
 L>0.966+2n\tan\frac{S_0-0.966}{2n}.
\]
\end{theorem}

The right side tends down to $S_0$ as $N$ grows. The three extra
pieces in $N+3$ come from the changes of projection centre.
The floor of 35 keeps the parameter $\lambda$ of Section~\ref{sec:finite}
at most $1.05$. At 35 and 36 edges the bound gives $L>16.207$
and $L>16.197$, respectively, without individual edge restrictions.

\subsection{A family of constrained trefoils}
Measure lengths in clearance units. We require distance at least one
between vertices at cyclic separation at least three and between
edges at cyclic separation at least four. These cutoffs distinguish
points from whole edges. For example, edges three indices apart
can have endpoints only two bonds apart. At separation four the
turn cap $30^\circ$ is the largest covered by Theorem~\ref{thm:universal}.

\begin{theorem}[Trefoil vertex counts]\label{thm:main}
For every
\[
 0.45411\le E\le0.46353,\qquad
 29.985^\circ\le\theta\le30^\circ,
\]
the least number of vertices of an embedded trefoil satisfying
these clearances, with all edges of length $E$ and turns at most
$\theta$, is 36 or 37. The same holds if edges may have any
positive lengths in a prescribed interval with maximum $E$.
\end{theorem}

The lower bound uses only the upper limit on edge length. The
upper bound uses a single equilateral shape at different scales.
The largest $E$ comes from the length estimate and the smallest
$E$ from the clearance of the construction. Its largest turn
determines the lower endpoint we can certify for $\theta$.

A 54-backbone-atom Au(I) trefoil \cite{Li2024} motivates the
counting question. Backbone count and measured tightness can rank
knots differently \cite{Xu2025}. We choose a narrow bond interval
to study nearly equal steps and a clearance of $4$~\AA{} to give
a concrete scale. These geometric choices do not model the chemical
composition or establish realizability of a molecular backbone.

\begin{definition}[Benchmark $\model$]\label{def:benchmark}
In clearance units the bond interval is $[0.4475,0.455]$ and the
turn cap is $30^\circ$. We retain the redundant vertex test
\eqref{eq:B3} for direct comparison with the edge test
(Lemma~\ref{lem:B3-redundant}).
Write $\beta_i=\angle(v_{i-1}-v_i,v_{i+1}-v_i)$ for the internal
angle. A polygon is \emph{feasible} if it is an embedded trefoil
and satisfies the following conditions, with lengths in \AA.
\begin{align}
  1.79 &\le \lVert v_{i+1}-v_i\rVert \le 1.82,
       &&\tag{B1}\label{eq:B1}\\
  \beta_i &\ge150^\circ,
       &&\tag{B2}\label{eq:B2}\\
  \lVert v_i-v_j\rVert &\ge4.00
       &&\text{if }\sepcyc(i,j;N)\ge3,\tag{B3}\label{eq:B3}\\
  \dist(e_i,e_j)&\ge4.00
       &&\text{if }\sepcyc(i,j;N)\ge4.\tag{B4}\label{eq:B4}
\end{align}
Let $\Nstar$ denote the least vertex count of a feasible polygon.
\end{definition}

Taking $E=1.82/4$ in Theorem~\ref{thm:main} gives
$36\le\Nstar\le37$. More generally, replacing both clearance
thresholds by any $D$ in $[3.9264,4.0078]$~\AA{} preserves this
window, since $1.82/D$ stays in the stated interval.

\begin{corollary}[Conditional minimum]\label{cor:conditional}
If every regular $C^{1,1}$ trefoil of positive tube diameter has
length at least $16.3671$ times its supremal embedded normal tube
diameter, then $\Nstar=37$.
\end{corollary}

\subsection{Proof strategy}
For polygons the turn bound makes distance from a point of the knot strictly
increasing on both local branches inside its clearance ball.
This lets us apply the essential-secant argument of Denne, Diao
and Sullivan at the full clearance scale. An alternating quadrisecant
then divides the polygon into four arcs whose lengths can be estimated
separately (Section~\ref{sec:lower}).

Separate estimates lose information about the positions of the
arcs relative to one another. We recover some of it by following
the middle arc until it first becomes essential. The resulting
trisecant singles out a fifth point on the knot. For $L\le16.5$
this point must lie on the opposite arc. Splitting there gives
five radial projections whose angular lengths sum to at least
$5\pi$. The centre changes only three times, so at most $N+3$
straight pieces supply this angular travel. That observation alone
excludes 35 vertices in the benchmark (Section~\ref{sec:five}).

As $N$ grows, this counting argument alone gives a bound tending to
$5\pi$. To prove Theorems~\ref{thm:smooth}--\ref{thm:finite},
we find two points on different arcs that would come too close
if both arcs followed the shortest spherical paths. Section~\ref{sec:finite}
quantifies the extra length required for separation. In the benchmark
we also round a hypothetical 36-gon to obtain the conditional
implication (Section~\ref{sec:round}), and certify an explicit
37-gon by exact arithmetic (Section~\ref{sec:witness}).

\subsection{Relation to prior work}
DDS derive ropelength lower bounds from essential
quadrisecants and obstacle estimates \cite{DDS2006}; see also
\cite{DenneSurvey2016}. The alternating-quadrisecant existence theorem used
here is Denne's finite-total-curvature result \cite[Corollary~29]{Denne2005},
available as a dissertation and arXiv preprint. We transfer the DDS metric
argument at the full clearance scale, then use the straightness of each
edge and separation between arcs to strengthen the resulting bound.

Schoen \cite[Lemma~14.2 and Proposition~14.3]{SchoenUniversal}
uses the first essential part of the middle arc and recovers angular
travel on the opposite arc. In the difficult placement case we combine
the estimate corresponding to his equation~(31) with a projection
from $c$ that cancels the adverse angle. We then compare two points
selected by equal polar angles. Their separation gives a uniform
excess, and the count of straight pieces supplies a finite-edge
correction. We also use a related
variance identity for rounding \cite[supplement, Theorem~11.6]{SchoenTightest}.
That preprint claims a smooth lower bound above $16.371467$
(Theorem~1.1), which would imply $\Nstar=37$. We have not
independently verified either computer-assisted proof.

Baranska et al. \cite[Table~I and \S VII]{Baranska2004} extrapolate
a trefoil length of $32.742950$ in radius units. Their inscribed
curve at 2544 vertices gives an upper bound of $32.7433864$ subject
to numerical round-off. Dividing by two gives $16.371475$ and
$16.3716932$, respectively. The threshold in
Corollary~\ref{cor:conditional} lies about $0.027\%$ below the
extrapolation.

Related discrete models address different constraints or limits.
Millett--Rawdon optimize equilateral polygonal ropelength at fixed edge counts
\cite[Section~4]{MillettRawdon2003}. Ashton et al. combine curvature with
vertex-separated distance constraints; at threshold one their equilateral
feasible set agrees with Rawdon thickness
\cite[Definitions~2.4--2.5 and Theorem~2.6]{ACPR2011}.
Scholtes proves $\Gamma$-convergence to smooth ropelength and normalized
subsequential convergence of almost minimizers
\cite[Theorem~1.1 and Corollary~1.2]{Scholtes2014}.

Excluded-volume vertex counts also predate this benchmark. Diao treats the
cubic lattice \cite{Diao1993}. In the pearl-necklace model, congruent
nonoverlapping balls touch their two neighbors. Maehara--Oshiro construct a
15-pearl trefoil \cite[Theorem~3]{MaeharaOshiro1999} and prove a universal
ten-pearl floor \cite[Theorem~1]{MaeharaOshiro2000}; Maehara later obtains
$11\le p(3_1)\le15$ for trefoils \cite[Theorem~8]{Maehara2007}.
Recent numerical constructions leave that minimum open \cite{Klotz2026}.
The pearl model has edge length equal to sphere diameter and no $150^\circ$
angle floor, so its count bounds do not apply to $\model$.

\section{Clearance balls and essential secants}\label{sec:lower}

We first derive local geometric control, then length bounds for essential arcs.
An alternating quadrisecant combines these estimates into a first
global bound. Write $\CDDS$ for the Denne--Diao--Sullivan constant
defined in Section~\ref{sec:essential-arcs}.

\begin{theorem}[Direct polygonal quadrisecant bound]\label{thm:polygonal-dds}
Under the hypotheses of Theorem~\ref{thm:universal},
$\Len(P)\ge D\,\CDDS$.
\end{theorem}

\subsection{Local geometry from turning and clearance}\label{sec:local-geometry}

At $v_i$ the exterior turning angle is $\theta_i=\pi-\beta_i$, and
$\TC(P)=\sum_i\theta_i$.
Fix an integer $m\ge3$, a clearance scale $D>0$, and
$0<\theta_{\max}\le\pi/[2(m-1)]$.  For any embedded nontrivial polygon
with turns at most $\theta_{\max}$, F\'ary--Milnor
\cite[Corollary~4.6]{Milnor1950} gives
\begin{equation}\label{eq:curvature-count}
 4\pi<\TC(P)\le N\theta_{\max},
 \qquad N>\frac{4\pi}{\theta_{\max}}\ge8(m-1)>2m+1.
\end{equation}
The last comparison follows from $8(m-1)-(2m+1)=6m-9>0$.
Thus the local edge-index windows used below do not wrap around the
cyclic index set.  For the benchmark this gives $N\ge25$.

For $x\in P$ put $\operatorname{supp}(x)=\{i:x\in e_i\}$, so an interior point of
an edge has one support index and $\operatorname{supp}(v_i)=\{i-1,i\}$.

\begin{lemma}[Clearance-ball geometry]\label{lem:clearance-ball}
With $m,D,\theta_{\max}$ as above, let $P$ be an embedded closed polygon
with positive edge lengths, $N>2m+1$ vertices, exterior turns at most
$\theta_{\max}$, and
\begin{equation}\label{eq:generic-clearance}
 \dist(e_i,e_j)\ge D\qquad\text{whenever }\sepcyc(i,j;N)\ge m.
\end{equation}
Put $\alpha_m=\sec((m-1)\theta_{\max}/2)\in(1,\sqrt2]$.
For every $x\in P$:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item $P\cap B(x,D)$ is one connected open subarc containing $x$, and the
       distance from $x$ increases strictly along either branch;
 \item if $y\in P\cap B(x,D)$, the local $x$--$y$ subarc has length at most
       $\alpha_m|x-y|\le\sqrt2\,|x-y|<\pi D/2$;
 \item if $p\in\gamma_{ab}$ and $|a-p|,|b-p|\ge D$, then the complementary arc
       $\gamma_{ba}$ avoids $B(p,D)$.
\end{enumerate}
Here $\gamma_{ab}$ is the oriented subarc from $a$ to $b$ and $\ell_{ab}$ its
length.
\end{lemma}

\begin{proof}
If $|x-y|<D$, then every $i\in\operatorname{supp}(x)$ and
$j\in\operatorname{supp}(y)$ satisfy $\sepcyc(i,j;N)\le m-1$;
otherwise \eqref{eq:generic-clearance} would give
$D\le\dist(e_i,e_j)\le|x-y|$.
For an interior point $x\in e_i$, the possible edge indices lie in
$i-m+1,\ldots,i+m-1$.  For $x=v_i$, intersect the windows of its
two support edges to obtain $i-m+1,\ldots,i+m-2$.
These are proper consecutive windows because $N>2m+1$.
Using \emph{all} support pairs also handles $y$ at a vertex.

On one branch from $x$, let $u_0,\ldots,u_k$ be the successive outward unit edge
directions before the branch leaves that window; there are at most $m-1$
turns, so for $j<k$
\[
 \angle(u_j,u_k)\le(k-j)\theta_{\max}\le(m-1)\theta_{\max}\le\pi/2,
 \qquad u_j\mathbin{\cdot}u_k\ge0.
\]
At an interior point of the $k$th piece write
$z-x=\sum_{j<k}\lambda_j u_j+t u_k$ with $\lambda_j\ge0$ and $t>0$; then
\[
 \tfrac12\tfrac{d}{dt}|z-x|^2
 =\sum_{j<k}\lambda_j(u_j\mathbin{\cdot}u_k)+t>0 .
\]
So each branch crosses every centered sphere at most once, and the support
observation excludes every other part of $P$.  This proves (i).

For (ii), the $x$--$y$ subarc spans at most $m$ edges, hence at most $m-1$
turns.  Its tangent indicatrix has length $T\le(m-1)\theta_{\max}$.
Let $w$ be its arclength midpoint, or its constant direction if $T=0$.
Every edge direction $u_j$ has spherical distance at most $T/2$ from $w$, so
\[
 |y-x|\ \ge\ w\mathbin{\cdot}(y-x)=\sum_j\ell_j\,(w\mathbin{\cdot}u_j)
 \ \ge\ \alpha_m^{-1}\sum_j\ell_j .
\]
The case $x=y$ has zero local length, and $\alpha_m\le\sqrt2<\pi/2$
gives the remaining inequalities.  Finally (iii) follows from (i):
the connected local arc through $p$ cannot cross either endpoint $a$ or $b$,
both of which lie outside the open ball.
\end{proof}

\subsection{Essential secants and arc-length estimates}\label{sec:essential-arcs}

The local geometry now supplies the topological input: a sufficiently short
secant cannot be essential. We use essential arcs and secants exactly as in
\cite[Section~5]{DDS2006}.
Briefly, one perturbs the chord $[a,b]$ arbitrarily slightly to an arc $\Gamma$ for
which $P\cup \Gamma$ is an embedded $\Theta$-graph; the parallel of
$\gamma_{ab}\cup \Gamma$ normalized to have linking number zero with $P$ then
represents a class in $\pi_1(\RR^3\setminus P)$, and $\gamma_{ab}$ is
\emph{essential} if arbitrarily small perturbations can make that class
nontrivial.  A secant is essential when both complementary arcs are.

\begin{lemma}[Short secants and arcs are inessential]\label{lem:short-secant}
Assume the hypotheses of Lemma~\ref{lem:clearance-ball} and let $a,b\in P$ be distinct with
$|a-b|<D$.  Then the local $a$--$b$ arc supplied by
Lemma~\ref{lem:clearance-ball}(i) is inessential, and so is the secant $ab$.  In
particular every essential secant $ab$ satisfies $|a-b|\ge D$.
\end{lemma}

\begin{proof}
We first show that the local arc is boundary-parallel, an unknotted proper arc
in the ball. Its complement has cyclic fundamental group, so a loop there
with zero linking number is null-homotopic. This will make the normalized
parallel in the definition of essentiality trivial.

Choose a regular radius $|a-b|<R<D$, so that the sphere of
radius $R$ about $a$ contains no vertex of $P$.  By
Lemma~\ref{lem:clearance-ball}, $P_R:=P\cap\overline B(a,R)$ is a proper arc
made of two radially monotone branches.  It is boundary-parallel: write the two
intersections with the sphere of radius $\rho$ as $a+\rho q_-(\rho)$ and
$a+\rho q_+(\rho)$.  These directions are piecewise smooth in $\rho$ and
constant near zero, where both branches are straight.  Piecewise-smooth isotopy
extension for their path in the ordered configuration space of two points of
$S^2$ supplies a piecewise-smooth family of embedded spherical arcs $A_\rho$
joining $q_-(\rho)$ to $q_+(\rho)$, also constant near zero.  On the quotient
disk obtained by collapsing $\{0\}\times[0,1]$, set
$F(\rho,t)=a+\rho A_\rho(t)$ for $0\le\rho\le R$, $0\le t\le1$.  Distinct
positive $\rho$-slices lie on disjoint spheres, and the interior of each slice
misses the only two points of $P$ on that sphere; constancy near zero makes $F$
a cone over an embedded arc of the sphere. To see the local flatness
and complement explicitly, take the initial joining arc to be the
image of a semicircle under a sphere homeomorphism sending its poles
to the two initial directions. Compose that homeomorphism with the
isotopy on each sphere. Keeping the radius fixed gives a homeomorphism
of the closed ball, continuous with continuous inverse at the centre
because radii are preserved. It carries a flat half-disk to $F$ and
its diameter to $P_R$. Deleting the diameter from the open ball
leaves a space retracting onto a meridian circle, hence
\begin{equation}\label{eq:tangle-pi-one}
 \pi_1\bigl(B(a,R)\setminus P_R\bigr)\cong\mathbb Z,
\end{equation}
generated by a local meridian.  Under inclusion this is a global meridian, so
the exponent of a local loop equals its linking number with $P$.

Let $\alpha$ be the local $a$--$b$ arc and fix $0<\varepsilon_0<R-|a-b|$.
Consider \emph{every} $\varepsilon_0$-perturbation $\Gamma$ of $[a,b]$ for which
$P\cup \Gamma$ is an embedded $\Theta$-graph.  Both $\alpha$ and $\Gamma$ lie in
$B(a,R)$, so a thin parallel of $\alpha\cup \Gamma$ can be chosen there and framed to
be the normalized parallel, whose linking number with $P$ is zero.  By
\eqref{eq:tangle-pi-one} it is then null-homotopic already in
$B(a,R)\setminus P_R\subset\RR^3\setminus P$, so every such $\Gamma$ is
inessential.  Because the definition quantifies only over disjoint
perturbations $\Gamma$, this also covers a literal chord meeting the local arc.
Hence $\alpha$, and so $ab$, is not essential.
\end{proof}

The remaining estimates convert this topological restriction into length.
The dimensionless function $f$ gives the contribution of an endpoint to a path
forced around a unit ball; $g$ bounds an essential arc in terms of the distance
between its endpoints. Define
\begin{align*}
 f(u)&=\sqrt{u^2-1}+\arcsin(1/u), &&u\ge1,\\
 g(u)&=
 \begin{cases}
  2\pi-2\arcsin(u/2),&1\le u\le2,\\
  \pi,&u\ge2,
 \end{cases}
 &&\CDDS=2\pi+\inf_{u\ge1}\{2f(u)+g(u)+u\}.
\end{align*}
Here $g$ is nonincreasing with $g(1)=5\pi/3$. The quadrisecant argument in
Section~\ref{sec:quadrisecant} will explain the combination defining $\CDDS$.

\begin{proposition}[Essential-arc estimate]\label{prop:essential-arc}
Under the hypotheses of Lemma~\ref{lem:clearance-ball}, every essential arc $\gamma_{ab}$ has
$\ell_{ab}\ge\pi D$.  If in addition $|a-b|\ge D$, then
\begin{equation}
 \ell_{ab}\ge D\,g(|a-b|/D).
\end{equation}
\end{proposition}

\begin{proof}
This follows \cite[Lemmas~8.1--8.2 and Corollary~8.3]{DDS2006}; we give the
polygonal substitutions. We first obtain $\pi D$ by forcing an initial arc
around a clearance ball, then sharpen the bound using the endpoint distance.
Put $F_D(r)=Df(r/D)$; a rectifiable arc outside
$B(p,D)$ joining points on opposite rays at distances $r,s\ge D$ has length at
least $F_D(r)+F_D(s)$ \cite[Lemma~4.3 and Corollary~4.4]{DDS2006}.

\par\smallskip\noindent\emph{The basic bound $\ell_{ab}\ge\pi D$.}
Starting from $a$, let $\gamma_{aq}$ be the first essential initial subarc,
which exists because the initial subarcs of diameter less than $D$ are
inessential by Lemma~\ref{lem:short-secant} and essentiality is closed for distinct endpoints
\cite[Remark~5.2 and \S6]{DDS2006}. Indeed, on the fixed polygon
a small slide of each endpoint along the knot extends in disjoint
local ball charts to an ambient isotopy preserving the knot and
moving points arbitrarily little. In a straightened arc chart one
can interpolate the slide to the identity near the boundary.
This transports essential perturbations to the limiting endpoints
while their distance to the limiting chord tends to zero.  The arcs-becoming-essential theorem
\cite[Theorem~7.1]{DDS2006} supplies an essential reversed trisecant $apq$.
This applies even when the chord overlaps an edge, since the proof allows
infinitely many intersection points and compares two chord perturbations
by a finite word in the knot group.
The secants $ap$ and $pq$ are essential, so Lemma~\ref{lem:short-secant} gives
$|a-p|,|p-q|\ge D$.  Since $q$ was first, $p\notin\gamma_{aq}$, which is the
reversed knot order used here; Lemma~\ref{lem:clearance-ball}(iii) keeps
$\gamma_{aq}$ outside $B(p,D)$, and therefore
\begin{equation}\label{eq:essential-pi-D}
 \ell_{ab}\ge\ell_{aq}\ge2F_D(D)=\pi D.
\end{equation}
\par\smallskip\noindent\emph{The endpoint-dependent bound.}
Now assume $d_{ab}=|a-b|\ge D$. If $d_{ab}\ge2D$,
\eqref{eq:essential-pi-D} suffices.  For $D\le d_{ab}<2D$, it remains to prove
$\ell_{ab}\ge Dg(d_{ab}/D)$, whose right-hand side is at most $5\pi D/3$.
Essentiality of a single arc does not imply $d_{ab}\ge D$: when endpoints are
close, the local arc can be inessential and its complementary arc essential.
The extra hypothesis is automatic when the secant $ab$ is essential.

\par\smallskip\noindent\emph{Case 1: $\ell_{qb}\ge2\pi D/3$.}
The initial arc and the remaining tail already suffice:
\eqref{eq:essential-pi-D} gives $\ell_{ab}\ge5\pi D/3$.

For the remaining cases, $\ell_{qb}<2\pi D/3$, and $b$
lies on the essential arc $\gamma_{qp}$: that arc has length at least $\pi D$
while $\ell_{qb}<2\pi D/3$, so $p$ cannot occur before $b$.

\par\smallskip\noindent\emph{Case 2: $\ell_{qb}<2\pi D/3$ and $|b-p|\ge D$.}
The whole arc $\gamma_{ab}$ stays outside $B(p,D)$, so projection gives the
required estimate. Metric
projection to the closed ball is nonexpansive and agrees outside with radial
projection to its sphere; the projected arc contains the antipodal projected
points of $a$ and $q$, and the spherical-distance calculation of
\cite[Lemma~8.2]{DDS2006} gives
$\ell_{ab}\ge2\pi D-2D\arcsin(d_{ab}/2D)=Dg(d_{ab}/D)$ directly.

\par\smallskip\noindent\emph{Case 3: $\ell_{qb}<2\pi D/3$ and $|b-p|<D$.}
We bound the short local tail and apply the obstacle estimate to an earlier
essential arc. The local $b$--$p$ arc is the corresponding part of
$\gamma_{qp}$, since the other arc contains $q$ with $|q-p|\ge D$; so
Lemma~\ref{lem:clearance-ball}(ii) gives
$\ell_{bp}\le\alpha_m|b-p|<\alpha_m D$.
Let $\gamma_{qy}$ be the first essential initial subarc of $\gamma_{qp}$;
another application of \cite[Theorem~7.1]{DDS2006} gives an essential trisecant
$qxy$ whose two consecutive secants are essential, so
$|q-y|=|q-x|+|x-y|\ge2D$.  Moreover $\ell_{qy}\ge\pi D>\ell_{qb}$, so
$y$ lies after $b$ and at or before $p$ on the local $b$--$p$ arc, and
$u=|p-y|/D\in[0,1)$.  The triangle inequality and the local length bound give
\[
 |p-q|\ge |q-y|-|p-y|\ge D(2-u),
 \qquad
 \ell_{by}=\ell_{bp}-\ell_{yp}<D(\alpha_m-u),
\]
so $\ell_{qb}=\ell_{qy}-\ell_{by}>D(\pi-\alpha_m+u)$, while the opposite-ray
obstacle estimate gives $\ell_{aq}\ge D\{\pi/2+f(2-u)\}$.  Consequently
\[
 \ell_{ab}>D\{3\pi/2-\alpha_m+f(2-u)+u\}
 \ge D\Bigl\{\tfrac{5\pi}{3}+\sqrt3-\alpha_m\Bigr\}
 >\frac{5\pi D}{3},
\]
the middle inequality because $f'(r)=\sqrt{r^2-1}\,/\,r<1$ makes $f(2-u)+u$
increasing, minimized at $u=0$ where $f(2)=\sqrt3+\pi/6$.
The last inequality uses $\alpha_m\le\sqrt2<\sqrt3$.
Retaining the local $\alpha_m|b-p|$ estimate in place of the smooth
unit-scale bound $\ell_{bp}\le\pi/2$ used in
\cite[Lemma~8.2]{DDS2006} is what produces the strict improvement
$3\pi/2-\alpha_m>\pi$ in this subcase.
\end{proof}

\subsection{The quadrisecant bound and vertex count}\label{sec:quadrisecant}

An alternating quadrisecant has line order $a,b,c,d$ and cyclic knot order
$a,c,b,d$. The four arcs in Figure~\ref{fig:quadrisecant} partition the polygon;
the preceding estimates bound their lengths at the same clearance scale $D$.

\begin{figure}[ht]
\centering
\includegraphics[width=0.9\linewidth]{output/figures/alternating_quadrisecant.png}
\caption{The four-arc partition in the quadrisecant proof. The secant distances
are $r=|a-b|$, $s=|b-c|$, and $t=|c-d|$; the oriented arcs have lengths
$\ell_{ac},\ell_{cb},\ell_{bd},\ell_{da}$. Lemma~\ref{lem:clearance-ball}
supplies the ball avoidance used to bound each arc in the proof of
Theorem~\ref{thm:polygonal-dds}. Lengths and angles are not to scale.}
\label{fig:quadrisecant}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:polygonal-dds}]
By \eqref{eq:curvature-count}, $N>2m+1$, so
Lemma~\ref{lem:clearance-ball} applies.  A polygon has finite total curvature,
so Denne's theorem \cite[Corollary~29]{Denne2005} gives four collinear points
$a,b,c,d$ in that line order and in cyclic knot order $a,c,b,d$, whose middle
secant $bc$ is essential.  Her $n$-secants are by definition tuples no two of
whose points lie on a common straight subarc of the knot, a restriction she
notes is strict precisely for polygons; so $a,b,c,d$ lie on four distinct edges
and the cyclic knot order is well defined.  Put $r=|a-b|$, $s=|b-c|$,
$t=|c-d|$.

Lemma~\ref{lem:short-secant} gives $s\ge D$.  If $r<D$ then the local $a$--$b$
arc in $B(a,D)$ would be one of the two complementary knot arcs; but those
contain $c$ and $d$ respectively, while $|a-c|=r+s>D$ and $|a-d|=r+s+t>D$,
contradicting Lemma~\ref{lem:clearance-ball}(i).  Hence $r\ge D$, and
symmetrically $t\ge D$.

Lemma~\ref{lem:clearance-ball}(iii) shows that $\gamma_{ac}$ avoids $B(b,D)$,
that $\gamma_{bd}$ avoids $B(c,D)$, and that $\gamma_{da}$ avoids both balls.
The obstacle estimates of \cite[Lemma~4.3, Corollary~4.4, and
Lemma~4.5]{DDS2006}, together with Proposition~\ref{prop:essential-arc}
applied to the essential arc $\gamma_{cb}$ with $s\ge D$, give
\begin{gather*}
 \ell_{ac}\ge D\{f(\tfrac rD)+f(\tfrac sD)\},\qquad
 \ell_{cb}\ge Dg(\tfrac sD),\qquad
 \ell_{bd}\ge D\{f(\tfrac sD)+f(\tfrac tD)\},\\
 \ell_{da}\ge D\{f(\tfrac rD)+\tfrac sD+f(\tfrac tD)\}.
\end{gather*}
These four arcs partition $P$.  Summing, and minimizing the independent $r$- and
$t$-terms using $\min_{u\ge1}f=f(1)=\pi/2$,
\[
 \Len(P)\ \ge\ D\bigl(2f(\tfrac rD)+2f(\tfrac sD)+g(\tfrac sD)+\tfrac sD
 +2f(\tfrac tD)\bigr)\ \ge\ D\,\CDDS .
\]
The summation follows \cite[Theorem~9.4]{DDS2006}.
Lemmas~\ref{lem:clearance-ball} and~\ref{lem:short-secant} and
Proposition~\ref{prop:essential-arc} provide the ball avoidance,
secant separation and essential-arc bounds used there. The obstacle
calculations apply to rectifiable arcs once avoidance is established.

The cited existence theorem obtains essentiality for arbitrary
finite-total-curvature knots by generic polygonal approximation and a limit
argument, so no genericity of $P$ is assumed.
\end{proof}

\begin{remark}[What the four arcs give]\label{cor:lower-35}
If every edge has length at most $\ell_{\max}$, then the length
bound and \eqref{eq:curvature-count} give
\[
 N\ge\max\left\{\left\lfloor4\pi/\theta_{\max}\right\rfloor+1,\,
                \left\lceil D\CDDS/\ell_{\max}\right\rceil\right\}.
\]
In the benchmark this gives $N\ge35$, since
$15.66<\CDDS\le14\pi/3+1<15.925$ by
\cite[Lemma~9.1(4) and Theorem~9.4]{DDS2006} and the test value $u=1$.
To exclude 35 we must retain more than the four separate length estimates.

For comparison, Rawdon's polygonal thickness \cite[Definitions~6--7]{Rawdon2000}
is at least $D/2$ here. The minimum radius is at least
$1.79/(2\tan15^\circ)>D/2$, and Lemma~\ref{lem:clearance-ball}
excludes doubly critical pairs closer than $D$.
The smoothing guarantee of \cite[Theorems~3.2 and~6.1]{Rawdon2003}
applies since $\pi/6<2\arccos(2/3)$. It preserves a fraction
$\rho=2-\sec(\pi/12)$ of the thickness without increasing length.
With $0.96<\rho<0.97$, the smooth DDS bound by this route gives
$\lceil 200\rho\CDDS/91\rceil=34$.
\end{remark}

\section{Five radial projections and the exclusion of 35 edges}\label{sec:five}
In this section and the next we work with either a polygon as in
Theorem~\ref{thm:universal} scaled by $1/D$, or a knot as in
Theorem~\ref{thm:smooth} scaled by $1/\tau(K)$. Denote the resulting
length by $L$. We spell out the inputs for the second case so that
no approximation of a smooth knot by polygons is needed.

\newpage
\begin{lemma}[Common geometric hypotheses]\label{lem:common}
In both normalizations the knot is rectifiable and has the following
properties. All balls below are open.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Points at distance less than one are joined along the knot
by an arc of length less than $\pi/2$.
\item If $p\in\gamma_{xy}$ and $|x-p|,|y-p|\ge1$, then
$\gamma_{yx}$ avoids $B(p,1)$.
\item Every essential secant has length at least one. Every
essential arc $\gamma_{xy}$ has length at least $\pi$, and at least
$g(|x-y|)$ when $|x-y|\ge1$.
\item There is an alternating quadrisecant in line order $a,b,c,d$
and knot order $a,c,b,d$ with $bc$ essential. All three consecutive
line distances are at least one.
\item On $\gamma_{cb}$ there is a first endpoint $q$ for which
$\gamma_{cq}$ is essential. There is a point $z$ of the knot in the
open segment $cq$ with $cz,zq$ essential secants and
$z\notin\gamma_{cq}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For polygons, (i) and (ii) are Lemma~\ref{lem:clearance-ball}(ii)--(iii).
Lemma~\ref{lem:short-secant} and Proposition~\ref{prop:essential-arc}
give (iii). The proof of Theorem~\ref{thm:polygonal-dds} gives (iv).

For smooth knots the diameter normalization in Section~1 gives
unit DDS thickness. For $|x-y|<1$, DDS Lemma~3.1 gives a connecting
arc of length at most $\arcsin|x-y|<\pi/2$ (use the segment itself
on a common straight subarc). Their Corollary~3.2 gives (ii),
and Lemma~8.1 and Corollary~8.3 give (iii). Their Theorem~9.6 gives
the quadrisecant. The middle distance is at least one by (iii)
and the outer distances by their Lemma~4.2. These references are
to \cite{DDS2006}.

In either case $\gamma_{cb}$ is essential by (iv). By (iii)
essential initial arcs cannot shrink to $c$. Essentiality is closed
for distinct endpoints by the endpoint argument in the proof of
Proposition~\ref{prop:essential-arc} for polygons and by
\cite[Proposition~6.2]{DDS2006} applied to a constant sequence
for smooth knots. Hence there is a first essential initial arc
$\gamma_{cq}$, possibly with $q=b$. It is a limit of inessential
initial arcs, so \cite[Theorem~7.1]{DDS2006} gives the stated
trisecant. If $z\in\gamma_{cq}$, the essential arc $\gamma_{cz}$
would contradict the choice of $q$.
\end{proof}

We use only these properties and estimates for rectifiable arcs
until we count straight pieces. In particular (ii) and (iv) give
the ball avoidance of Section~\ref{sec:quadrisecant} for
$\gamma_{ac},\gamma_{bd},\gamma_{da}$, so the same one-ball and
two-ball obstacle bounds apply \cite[Corollary~4.4 and Lemma~4.5]{DDS2006}.

\paragraph{Angular travel.} For an arc avoiding the open
unit ball about $p$, its \emph{sweep} about $p$ is the length on the
unit sphere of the path of directions from $p$. This counts all
angular travel, including reversals. It is at most the arc length
by radial projection.

Fix $a,b,c,d,q,z$ as in Lemma~\ref{lem:common}. The two outer
arcs $ac,bd$ already sweep at least $\pi$ each about $b,c$.
If $z$ lies on $da$, the angle saved on $cb$ by projecting about
$z$ must be made up on $da$. Figure~\ref{fig:five} shows why we
seek this placement.

\begin{figure}[ht]
\centering
\includegraphics[width=0.96\linewidth]{output/figures/five_projections.png}
\caption{The configuration in Lemma~\ref{lem:placement}.
Left, the secant lines determine the angles of $bcz$.
Right, the circle records only the order along the knot. The arcs
$za,ac$ share centre $b$, and $bd,dz$ share centre $c$. The point
$q$ marks a direction on $cb$ without changing its centre $z$.
The schematic illustrates distinct marks and is not to scale.}
\label{fig:five}
\end{figure}

\begin{lemma}[Sweep of a straight segment]\label{lem:segment}
A segment of length $l$ outside an open unit ball has sweep at most
$\omega(l)=2\arctan(l/2)$ about the centre. Its sweep is additive
at every subdivision point.
\end{lemma}
\begin{proof}
If the perpendicular foot lies on the
segment, the line distance is at least one, so for the two parts $x,y$
the angle is at most $\arctan x+\arctan y\le\omega(x+y)$. Otherwise the
angle is at most $\arctan l$, by resolving along and perpendicular to the
nearer endpoint radius. The spherical projection runs monotonically
along a minor great circle or is constant. Thus a marked point within
a segment does not increase its angular length for a fixed centre.
\end{proof}

Set $s=|b-c|$, $r_c=|c-z|$ and
$\eta(u)=f(u)-\pi/2=\sqrt{u^2-1}-\arccos(1/u)$ for $u\ge1$.
For three distinct points $b,c,z$ write
$\beta=\angle cbz$, $\chi=\angle bcz$ and $\psi=\angle czb$.
Their sum is $\pi$ even in the collinear case.

\begin{lemma}[Location of the auxiliary point]\label{lem:placement}
If $L\le16.5$, then $z$ lies in the interior of $\gamma_{da}$.
\end{lemma}

\begin{proof}
The ball avoidance and obstacle estimates in Section~\ref{sec:quadrisecant}
give
\[
 \ell_{ac},\ell_{bd}\ge\pi,\qquad \ell_{da}\ge\pi+s .
\]
By Lemma~\ref{lem:common}(iii),(v), $z$ lies outside $\gamma_{cq}$
and $r_c\ge1$, $u:=|q-z|\ge1$. Thus (ii) keeps this arc outside $B(z,1)$.
Its endpoints are on opposite rays, so
\[
 \ell_{cq}\ge\pi+\eta(r_c)+\eta(u).
\]
If $z\in\gamma_{qb}$, including $z=b$, the essential arc $\gamma_{qz}$
costs at least $\pi$, giving $L\ge5\pi+1$. This exceeds $16.5$, so $z$ is outside $\gamma_{cb}$.

If $z\in\gamma_{ac}$ then $|z-b|\ge1$ and $\gamma_{cb}$ avoids the
ball at $z$. Projection gives $\ell_{az}\ge\pi-\beta$ about $b$ and
$\ell_{qb}\ge\pi-\psi$ about $z$. Their sum is at least $\pi$.
Also $\gamma_{zc}$ is essential, so $\ell_{zc}\ge\pi$. Together with
$\ell_{cq},\ell_{bd},\ell_{da}$ this gives $L\ge5\pi+1$.

Suppose now that $z\in\gamma_{bd}$. The essential arc from $q$ through
$b$ to $z$ costs at least $g(u)$, and $\ell_{zd}\ge\pi-\chi$ by projection
about $c$. Adding $\ell_{ac},\ell_{cq},\ell_{da}$ yields
\begin{equation}\label{eq:firstplacement}
 L\ge4\pi+1+\eta(u)+g(u)-\chi .
\end{equation}
For a bound with the opposite sign of $\chi$, view the arc $qb$
from $c$. For $q\ne b$, the complementary arc contains $c$, and
$|c-q|=r_c+u$ and $|c-b|=s$ are at least one. Thus $\gamma_{qb}$
avoids $B(c,1)$ by Lemma~\ref{lem:common}(ii)
(Lemma~\ref{lem:clearance-ball}(iii) or \cite[Corollary~3.2]{DDS2006}).
It sweeps at least
$\chi$, because $q$ and $z$ lie on the same ray from $c$.
For radius $\rho\ge1$ and spherical arclength $\sigma$,
\[
 d\ell\ge d\sigma+|d\eta(\rho)|,
 \qquad (\eta'(\rho))^2+\rho^{-2}=1.
\]
This follows by Cauchy's inequality in polar coordinates, almost
everywhere in arclength. Thus
\[
 \ell_{qb}\ge\chi+\eta(r_c+u)-\eta(s),\qquad
 \ell_{bd}\ge\pi+\eta(s).
\]
The second inequality is the opposite-ray estimate about $c$.
These bounds also apply if $q=b$, when $\chi=0$ and the first
difference vanishes. Summing with $ac,cq,da$ gives
\[
 L\ge4\pi+1+\eta(u)+\eta(1+u)+\chi .
\]
Averaging with \eqref{eq:firstplacement} cancels $\chi$ and gives
\[
 L\ge4\pi+1+\tfrac12\{g(u)+2\eta(u)+\eta(1+u)\}.
\]
The expression in braces exceeds $5.91$. Indeed convexity gives
$\eta(v)\ge fv-\arcsin f$ for $0\le f<1$ by tangency at
$v=(1-f^2)^{-1/2}$. Hence $\eta(1+u)>.866(1+u)-1.048$ using
$f=\sqrt3/2$. For $\eta(u)$ use $.25u-.253$ on $[1,1.5]$ and
$.75u-.85$ on $[1.5,2]$. Here $\sin(.253)>.25$ and
$\sin(.85)>.75$ by the degree-seven lower polynomial.
After substitution each bound is concave since $g$ is concave
on $[1,2]$. At the respective pairs of endpoints the bounds exceed
$(5.913,5.944)$ and $(6.250,5.991)$, using $\pi>3.14159$.
For $u\ge2$ the original expression increases. Thus
$L>4\pi+1+5.91/2>16.5$, a contradiction.
\end{proof}

\begin{proposition}[Five arcs and three centres]\label{prop:five}
In either setting, if $L\le16.5$,
five consecutive arcs of the knot have total sweep at least $5\pi$
about centres on the knot. Each arc avoids the corresponding open unit
ball, and the centre changes only three times. For an $N$-gon this implies
\[
 L\ge \min\left\{16.5,\ 2(N+3)\tan\frac{5\pi}{2(N+3)}\right\}.
\]
If also every normalized edge has length at most $E$, then for
$L\le16.5$ we have
\[
 5\pi\le (N-3)\omega(E)+6\omega(E/2),\qquad
 \omega(l)=2\arctan(l/2).
\]
\end{proposition}

\begin{proof}
Assume $L\le16.5$. Lemma~\ref{lem:placement} puts $z$ on
$\gamma_{da}$, which avoids the balls at $b,c$. In particular
$|z-b|\ge1$, so $\gamma_{cb}$ avoids the open unit ball at $z$.
The following table gives the entire partition and its angular demands.
\[
\begin{array}{c|ccccc}
 \text{arc}& ac&cb&bd&dz&za\\
 \text{centre}&b&z&c&c&b\\
 \text{minimum sweep}&\pi&2\pi-\psi&\pi&\pi-\chi&\pi-\beta
\end{array}
\]
The middle projection passes through the antipode of its starting
direction at $q$, then sweeps at least $\pi-\psi$ to $b$. This includes
$q=b$, in which case $\psi=\pi$. The last two sweeps sum to at least
$\pi+\psi$. Thus the five arcs together require at least
\[
  \pi+(2\pi-\psi)+\pi+(\pi+\psi)=5\pi .
\]
The centre does not change at $a$ or $d$. This proves the common
assertion. For a polygon the three longer
arcs $zac,cb,bdz$ use at most $N+3$ straight pieces in all, cutting
only at $z,c,b$. By Lemma~\ref{lem:segment} and concavity of $\omega$, padding by zeros,
\[
 5\pi\le(N+3)\omega\bigl(L/(N+3)\bigr).
\]
Inversion gives the length bound since $N>2m+1$.
A cut of a piece of length $l\le E$ increases the sum of capacities
by at most $2\omega(l/2)-\omega(l)$, increasing in $l$ by concavity.
Starting from $N\omega(E)$ and adding at most three such increments
proves the edge-cap assertion, including cuts at vertices.
\end{proof}

\begin{corollary}[Benchmark exclusion by radial projection]\label{cor:exclude35}
Every feasible polygon in benchmark $\model$ has at least 36 vertices.
\end{corollary}

\begin{proof}
For $N\le35$, the benchmark gives $L\le35(1.82/4)=15.925$.
Since $\tan u/u$ increases on $(0,\pi/2)$,
Proposition~\ref{prop:five} requires $L\ge76\tan(5\pi/76)>15.935$.
The last inequality follows from $\pi>3.14159$ and $\tan u\ge u+u^3/3+2u^5/15$,
obtained by integrating $(\tan u)'=1+\tan^2 u$ successively from zero.
\end{proof}

\section{A uniform length excess and the finite-edge bound}\label{sec:finite}
As $N$ increases, the lower bound in Proposition~\ref{prop:five}
tends to $5\pi$. We now show why this limit cannot be approached.
Two arcs must pass one another while staying a unit apart. If they
follow short paths on their respective unit spheres, they come too
close. We quantify the extra length required for a change in radius
or direction. Keeping the cost of straight pieces in the same
estimate yields Theorem~\ref{thm:finite}.

\subsection{Measuring angular and radial motion}
Use the three arcs $zac,cb,bdz$ of Proposition~\ref{prop:five},
with respective centres $b,z,c$. Fix $1\le\lambda\le1.05$ and put
$\xi=\lambda-1$, $x=\sqrt \xi$. We measure sweep inside radius
$\lambda$ and scaled arclength outside. With $\rho$ the radius
and $\sigma$ the unsigned spherical arclength, set
\[
 d\mu=\begin{cases}d\sigma&\rho<\lambda,\\
 d\ell/\lambda &\rho\ge\lambda,\end{cases}
 \quad H(r)=\eta(\max(1,r/\lambda)),\quad
 \alpha(r)=\arccos(\min(1,\lambda/r)).
\]
Write $Q$ for the sum of the three measures. At $\lambda=1$ it
equals $L$. For $\lambda>1$ we need to bound the difference
between $\lambda Q$ and $L$. We do this one straight piece at a time.

\begin{lemma}[Straight pieces]\label{lem:straight}
On a straight piece of length $l$ with fixed centre,
\[
 \lambda\mu-l\le h_\lambda(l):=\lambda\omega(\min(l,2x))-\min(l,2x)
 \le 2(\lambda\arctan x-x).
\]
The function $h_\lambda$ is nondecreasing and concave.
\end{lemma}
\begin{proof}
The part inside radius $\lambda$ is connected or empty. If it has
length $v$, Lemma~\ref{lem:segment} gives $\lambda\mu-l\le
\lambda\omega(v)-v$. The derivative of the right side is
$\lambda/(1+v^2/4)-1$, decreasing to zero at $2x$ and negative
thereafter.
\end{proof}

\begin{lemma}[Radial contributions]\label{lem:radial}
On any subarc with fixed centre, sweep $\Theta$ and endpoint radii
$r,t$, we have $\mu\ge\Theta+|H(r)-H(t)|$. If $\Theta\ge\alpha(r)$,
then $\mu\ge\Theta+H(r)$. If $\Theta\ge\alpha(r)+\alpha(t)$, then
$\mu\ge\Theta+H(r)+H(t)$.
\end{lemma}
\begin{proof}
Above radius $\lambda$ we have
$d\ell^2=d\rho^2+\rho^2d\sigma^2$ and
$(\lambda H'(\rho))^2+(\lambda/\rho)^2=1$.
Hence $d\mu\ge d\sigma+|dH|$ by Cauchy's inequality, with equality
below $\lambda$. This proves the first assertion. For the other two,
split at the minimum radius $w$ and apply the first assertion twice
if $w\le\lambda$. Otherwise $\lambda\mu$ is arclength, hence at least
\[
 w(\Theta+\eta(r/w)+\eta(t/w))
\]
by the difference estimate on each side of the minimum with
cutoff $w$ (the polar-coordinate argument works for every cutoff
at least one). The derivative of this expression
in $w$ is $\Theta-\arccos(w/r)-\arccos(w/t)$. Under the last hypothesis
it is nonnegative throughout the interval from $\lambda$ to the minimum
radius, so we may substitute $\lambda$. For the one-end estimate drop
$\eta(t/w)$ before differentiating.
\end{proof}

We may also cap all radii at any value at least $\lambda$.
Metric projection onto the corresponding closed ball preserves
directions and cannot increase $\mu$.

\begin{proposition}[Uniform excess in the three projections]\label{prop:excess}
In either setting of Section~\ref{sec:five}, if $L\le16.5$, then
\begin{equation}\label{eq:measure-floor}
 Q>5\pi+0.300-0.92\xi .
\end{equation}
\end{proposition}

We prove this by contradiction. Throughout the next two subsections
retain the hypotheses of Proposition~\ref{prop:excess} and suppose
$Q\le5\pi+U$, where $U=0.300-0.92\xi$.
Recall $s=|b-c|$, $r_c=|c-z|$ and put
$r_b=|b-z|$.

\subsection{Two points on different arcs}
\begin{lemma}[First radius bound]\label{lem:radius}
Every radius on the three arcs is below $1.36$. The triangle $bcz$
is acute, and every sweep of at least $\pi/2$ contributes at least
its sweep plus both endpoint potentials.
\end{lemma}
\begin{proof}
The merged arcs $zac,cb,bdz$ about $b,z,c$ each sweep at least
$\pi$, and their total sweep is at least $5\pi$. To bound a radius $r$,
split the arc there and apply Lemma~\ref{lem:radial} to its two parts.
Each side of triangle $bcz$ occurs twice as an endpoint radius.
The other two arcs contribute both endpoint potentials, cancelling the
subtracted terms. Hence $2H(r)\le U$. But
$2H(1.36)\ge1.632/\lambda-1.288>U$,
using $\sin(0.644)>0.6$ and checking the decreasing difference at
$\lambda=1.05$. Here and below we use the supporting lines
\[
 \eta(v)\ge fv-\arcsin f\quad(0\le f<1,\ v\ge1),
\]
obtained by taking the tangent at $v=(1-f^2)^{-1/2}$. In particular the triangle $bcz$ has
all sides in $[1,1.36]$. Its angles are acute with cosines below
$0.730$ by the cosine rule, maximizing at corners in each adjacent
side. Also $2\arccos(1/1.36)<\pi/2$, so Lemma~\ref{lem:radial} applies.
\end{proof}

Write $b=0$, $z=r_bu$, $|u|=1$, and take the unit vector $\nu$ perpendicular to $u$
in the triangle plane pointing away from $c$. Set $\theta=\pi/3$. Choose
\[
 y=z+\rho(-u/2+\sqrt3\,v/2)\in\gamma_{qb},\qquad
 p=R(u/2+\sqrt3\,v'/2)\in\gamma_{za},
\]
with $v,v'$ unit and perpendicular to $u$. Thus $\angle yzb=\angle zbp=\theta$.
Both points exist by continuity since the two endpoint angles
$\pi-\psi,\pi-\beta$ exceed $\theta$.

Why $\pi/3$? When $r_b=\rho=R=1$, the two circles on which $y,p$
lie coincide. The shortest spherical paths would put both points
at the same place. To keep them one unit apart requires a substantial
angle $\varphi=\angle(v,v')$, as Figure~\ref{fig:separation} shows.

\begin{figure}[ht]
\centering
\includegraphics[width=0.96\linewidth]{output/figures/angular_separation.png}
\caption{The special case $r_b=\rho=R=1$. Both marks have axial
coordinate $1/2$ measured from $b$ and distance $\sqrt3/2$ from
the axis $bz$. Viewed along that axis, a chord of length one
subtends $\arccos(1/3)$. This is the limiting angle for clearance
in this example. The proof allows all three radii to vary.}
\label{fig:separation}
\end{figure}

Define the nonnegative excesses
\[
 \varepsilon_1=\angle qzy-(2\pi/3-\psi),\qquad
 \varepsilon_2=\angle pba-(2\pi/3-\beta),\qquad \varepsilon=\varepsilon_1+\varepsilon_2.
\]
Write $\delta_z=r_b-1$, $\delta_y=\rho-1$, $\delta_p=R-1$, and
$F(t)=H(1+t)$, $\bar F(t)=H(\min(1+t,1.15\lambda))$.

\begin{lemma}[Sweep and radius at the two marks]\label{lem:marks}
Splitting the projected arcs at $y,p$ raises the lower bound for
the total sweep from $5\pi$ to $5\pi+\varepsilon$, by the spherical triangle
inequality. Adding radial contributions gives
\[
 \varepsilon+J+2H(s)+2H(r_c)\le U,
\]
where
\[
 J=\sum_{t=\delta_y,\delta_p}\{F(t)+0.75\bar F(t)\}
        +1.5\bar F(\delta_z)+0.5 F(\delta_z).
\]
The sum counts both occurrences if $\delta_y=\delta_p$. In particular
$0\le \varepsilon_1,\varepsilon_2\le \varepsilon\le U\le0.300$.
\end{lemma}
\begin{proof}
The arcs $ac,bd,dz,cq$ contribute both endpoint potentials. On $qy,pa$
the differences combine with the potentials at $q,a$ to give
$F(\delta_y)+F(\delta_p)$. On $yb,zp$ the sweep is at least $\pi/3$,
so we may include both potentials after truncation at $1.15\lambda$ since
$2\arccos(1/1.15)<\pi/3$. Alternatively on each of $yb,zp$
retain just the endpoint contribution $H(r_b)$, since
$\alpha(r_b)\le\arccos(1/1.36)<\pi/3$. Average these two estimates
with weights $0.75,0.25$.
\end{proof}

\subsection{How far apart can the marks be?}
Clearance gives a lower bound for $\varphi$. The extra sweep
$\varepsilon$ gives an upper bound. We compare them twice, first
to restrict the radii, then to rule out the remaining range.

\begin{lemma}[Angular separation]\label{lem:angular}
We have
\[
 1.515-1.75(\delta_y+\delta_p+\delta_z^2)<\varphi^2
 \le\varepsilon(4.619+3.90\delta_z+1.4\varepsilon).
\]
If $s,r_b,r_c\le1.15$, the upper bound improves to
$\varepsilon(4.619+3.38\delta_z+1.2\varepsilon)$.
\end{lemma}
\begin{proof}
\emph{Lower bound.}
We have $|y-p|\ge1$, since either connecting arc
contains $ac$ or $bd$ and hence has length at least $\pi$.
A distance below one would give a local arc of length below $\pi/2$
by Lemma~\ref{lem:common}(i). Expanding gives
\[
 1\le \delta_z^2+\delta_y^2+\delta_p^2-\delta_z \delta_y-\delta_z \delta_p-\delta_y \delta_p
      +\tfrac32(1+\delta_y)(1+\delta_p)(1-\cos\varphi).
\]
Consequently $1-\cos\varphi\ge(2/3)(1-\delta_y-\delta_p-\delta_z^2)$, by multiplication.
Indeed the discarded remainder after clearing denominators is
$\delta_y \delta_p(2+\delta_y+\delta_p)+\delta_z(\delta_y+\delta_p)+\delta_z^2(\delta_y+\delta_p+\delta_y \delta_p)\ge0$.
The function $(\arccos(1-t))^2$ is convex on $[0,2]$, since its
derivative $2\zeta/\sin\zeta$ with $\zeta=\arccos(1-t)$ increases.
Its tangent at $2/3$ gives
\[
 \varphi^2>1.515-1.75(\delta_y+\delta_p+\delta_z^2).
\]
Indeed $1.2309<\arccos(1/3)<1.231$ by the cosine series through
degrees ten and twelve.

\emph{Upper bound.}
For $\varphi_1=\angle(v,\nu)$, taking the scalar product of $y-z$ with
the unit direction of $q-z$, namely $u\cos\psi+\nu\sin\psi$,
gives
\[
 1-\cos\varphi_1=a_1\sin \varepsilon_1+(4/3-a_1/\sqrt3)(1-\cos \varepsilon_1),
 \qquad a_1=\cot\psi+1/\sqrt3 .
\]
The same formula holds for $\varphi_2=\angle(v',\nu)$ with
$a_2=\cot \beta+1/\sqrt3$ and $\varepsilon_2$. Both $a_1,a_2$ lie in
$[0.57,1.65]$. For $a=a_1$ we have $\varphi_1^2\le2a \varepsilon_1+1.4\varepsilon_1^2$.
Indeed put $V=2a \varepsilon_1+1.4\varepsilon_1^2$. Using
$\sin \varepsilon_1\le \varepsilon_1-0.16\varepsilon_1^3$ and $1-\cos \varepsilon_1\le \varepsilon_1^2/2$ gives
$1-\cos\varphi_1\le V/2-V^2/24\le1-\cos\sqrt V$.
The sufficient comparison
\[
 1.4-(2a+1.4\varepsilon_1)^2/12-4/3+0.577a+0.32a \varepsilon_1>0
\]
holds at the four corners of $[0.57,1.65]\times[0,0.30]$ and
hence throughout by separate concavity. With either variable fixed,
the product term is linear in the other and the square has a
negative coefficient. Also $\sqrt V<\pi$.

The sum $\cot\psi+\cot \beta$ is $r_b$ divided by the altitude from
$c$ to $bz$. That altitude is at least $\sqrt{1-r_b^2/4}$, since
its foot lies between the ends and the nearer end is within $r_b/2$
of the foot. The convex function $2v/\sqrt{1-v^2/4}$ lies below
its endpoint chord on $[1,1.36]$, whose slope is below $3.90$.
Thus for $\varphi=\angle(v,v')$, Cauchy's inequality gives
\[
 \varphi^2\le(\varphi_1+\varphi_2)^2
 \le \varepsilon(2a_1+2a_2+1.4\varepsilon)
 \le \varepsilon(4.619+3.90\delta_z+1.4\varepsilon).
\]
Here $8/\sqrt3<4.619$.

\emph{Smaller triangle.}
If all sides lie in $[1,1.15]$, then
$a_1,a_2\le1.39$ by the same corner test. We may replace
$1.4$ by $1.2$ in the angular bound. Indeed put $V=2a \varepsilon_1+1.2\varepsilon_1^2<1$.
Use $\sin \varepsilon_1\le \varepsilon_1-0.165\varepsilon_1^3$ and
$1-\cos\sqrt V\ge V/2-V^2/24+V^3/740$ by the degree-eight
cosine bound. It suffices that
\[
 1.2-(2a+1.2\varepsilon_1)^2/12-4/3+0.577a+0.33a \varepsilon_1+\varepsilon_1(2a)^3/370>0 .
\]
This holds at the four corners of $[0.57,1.39]\times[0,0.30]$
by separate concavity. Indeed its second derivatives in $a$ and
$\varepsilon_1$ are $-2/3+48a\varepsilon_1/370<0$ and $-1.2^2/6<0$,
respectively. Minimizing first in one variable and then in the other
therefore reduces both tests to the corners.
The altitude chord slope is now below $3.38$, proving the sharper bound.
\end{proof}

\begin{lemma}[Localization of the five radii]\label{lem:local}
The radii $s,r_c,r_b,\rho,R$ are below $1.15$, and
$\varepsilon>0.16$.
\end{lemma}
\begin{proof}
Since $0.254\le U\le0.300$, we have $4.619+1.4U>4.97$ and
$3.90U\le1.17$. Expand the first upper bound of
Lemma~\ref{lem:angular} at $U$, using Lemma~\ref{lem:marks} to
estimate $U-\varepsilon$. This gives
\[
 \varphi^2\le U(4.619+1.4U)+1.17\delta_z
       -4.97\{J+2H(s)+2H(r_c)\}.
\]
Put
\[
 \begin{split}
 \mathcal Y(t)&=4.97(F(t)+0.75\bar F(t))-1.75(t-\xi),\\
 \mathcal Z(t)&=4.97(0.5F(t)+1.5\bar F(t))-1.17t-1.75t^2+1.54\xi .
 \end{split}
\]
The lower bound of Lemma~\ref{lem:angular} now gives
\begin{align*}
 &\mathcal Y(\delta_y)+\mathcal Y(\delta_p)+\mathcal Z(\delta_z)
     +9.94(H(s)+H(r_c))\\
 &\qquad <U(4.619+1.4U)+5.04\xi-1.515<0.026 .
\end{align*}
For the last inequality, substitution gives an upper bound
$-0.0033+0.08\xi$ by convexity on $0\le \xi\le0.05$.

We claim $\mathcal Y>-0.015$ and $\mathcal Z>-0.008$ on $[0,0.36]$.
On $[0.15,0.36]$ the respective bounds improve to $0.055$ and $0.060$.

Up to $t_*=1.15\lambda-1\le0.2075$, use
$F(t)\ge f(t-\xi)/\lambda-(\arcsin f-f)$ for $t\ge \xi$,
with $f=0.212,0.163$ respectively. Indeed
$\arcsin(0.212)<0.21363$, $\arcsin(0.163)<0.16374$,
$4.97(1.75)(0.212)/1.05>1.75$ and $9.94(0.163)/1.05>1.54$,
where $1.17+1.75t<1.54$. Below $\xi$ use $F\ge0$.
On $[0.15,t_*]$ use instead
$F(t)\ge0.4(1+t)/\lambda-0.4116$ and replace $1.17+1.75t$
by $1.54$. Both resulting bounds increase with $t$ and decrease
with $\lambda$, giving more than $0.055$ and $0.10$, respectively, at $t=0.15,\lambda=1.05$.
Beyond $t_*$ the function $\mathcal Y$ increases by differentiation.
For $\mathcal Z$ use
\[
 \mathcal Z(t)\ge 4.97\{0.5(0.6(1+t)/1.05-0.644)+1.5(0.051)\}
               -1.17t-1.75t^2>0.06 ,
\]
by concavity and substitution at $0.15,0.36$, since
$\eta(1.15)>0.051$ by the support of slope $0.5$.
All arcsine comparisons follow from the lower sine polynomial
through degree seven.

If either $\delta_y$ or $\delta_p$ were at least $0.15$, the sum
would exceed $0.055-0.015-0.008=0.032$. For $\delta_z\ge0.15$
it would exceed $0.060-2(0.015)=0.030$. Both contradict the bound
$0.026$. Also $s,r_c<1.15$, since
$9.94 H(1.15)\ge9.94(0.4(1.15)/1.05-0.4116)>0.25$.
Substitution of $\delta_y,\delta_p,\delta_z\le0.15$ in the sharper
comparison of Lemma~\ref{lem:angular} excludes $\varepsilon\le0.16$.
\end{proof}

\subsection{The excess and the length bounds}
\begin{proof}[Proof of Proposition~\ref{prop:excess}]
Suppose $Q\le5\pi+U$ with $U=0.300-0.92\xi$. By Lemma~\ref{lem:local} the truncations in
Lemma~\ref{lem:marks} are inactive. Using both endpoint contributions
on $yb,zp$ without averaging gives
$\varepsilon+2(F(\delta_y)+F(\delta_p)+F(\delta_z))\le U$.
Since $4.619+1.2(U+\varepsilon)>5.1$,
\[
 \varphi^2\le U(4.619+1.2U)+1.014\delta_z
              -10.2\{F(\delta_y)+F(\delta_p)+F(\delta_z)\}.
\]
For $c=1.75,1.2765$ use the supporting slope $c\lambda/10.2$ to get
\[
 ct-10.2F(t)\le B_c(\lambda):=10.2\arcsin(c\lambda/10.2)-c .
\]
As $1.014+1.75\delta_z\le1.2765$, a necessary condition is
\[
 1.515<U(4.619+1.2U)+2B_{1.75}(\lambda)+B_{1.2765}(\lambda).
\]
The right side is convex in $\lambda$. At $\lambda=1,1.05$
the sums of the three $B$ terms are less than $0.02078,0.26292$
respectively. Upper bounds for the two arcsines in the same order are
$(0.172422,0.125477)$ and $(0.181137,0.131786)$, verified by the lower
sine polynomial through degree seven. At both ends the right side is
less than $1.515$, a contradiction. Table~\ref{tab:scalar} records
the margins using rational bounds on the inverse sines.
\end{proof}

\begin{table}[ht]
\centering\small
\caption{Scalar checks for placement and the excess estimate. Lower bounds round
down and upper bounds round up. The corner rows give minima over
the four corners in each test.}\label{tab:scalar}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llrr@{}}
\toprule
Comparison & Domain & Bound & Required \\
\midrule
Lemma~\ref{lem:placement}, length floor & $z\in\gamma_{bd}$ & $>16.521360$ & $>16.5$ \\
Lemma~\ref{lem:angular}, corner minimum & $a\le 1.65$ & $\ge 0.023916$ & $>0$ \\
Lemma~\ref{lem:angular}, corner minimum & $a\le 1.39$ & $\ge 0.002093$ & $>0$ \\
Lemma~\ref{lem:local}, upper sum & $\lambda=1$ & $\le -0.003300$ & $<0.026$ \\
Proposition~\ref{prop:excess}, final sum & $\lambda=1$ & $\le 1.514459$ & $<1.515$ \\
Lemma~\ref{lem:local}, upper sum & $\lambda=1.05$ & $\le 0.000549$ & $<0.026$ \\
Proposition~\ref{prop:excess}, final sum & $\lambda=1.05$ & $\le 1.513532$ & $<1.515$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorems~\ref{thm:smooth} and~\ref{thm:universal}]
Lemma~\ref{lem:common}(i) excludes two connecting arcs of length
at least $\pi$ for a chord shorter than one, as required in
Lemma~\ref{lem:angular}. The radial estimates apply in both settings
since paths of directions outside the balls are absolutely continuous
in arclength. No straight-piece estimate enters Proposition~\ref{prop:excess}.
For $L\le16.5$, set $\lambda=1$ in Proposition~\ref{prop:excess}.
Then $Q=L>5\pi+0.300$. For larger $L$ the conclusion is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Set
$u=(S_0-0.966)/(2n)$, $\lambda=\sec^2u$.
Then $u<0.219<\arctan\sqrt{0.05}$ by $\pi<22/7$, $\arctan t\ge t-t^3/3$ for $t\ge0$, and $n\ge35$.
Since $\tan u\le u/(1-u^2/2)$,
\[
 0.966+2n\tan u\le0.966+\frac{S_0-0.966}{1-0.219^2/2}<16.5.
\]
We may therefore assume $L\le16.5$. Summing
Lemma~\ref{lem:straight} over at most $n$ pieces gives
$\lambda Q\le L+2n(\lambda\arctan x-x)$.
Also $0.92\lambda\le0.966$. Since $\arctan x=u$ and $2nu=S_0-0.966$,
Proposition~\ref{prop:excess} gives
\[
 L>\lambda(S_0-0.92\xi)-2n(\lambda u-x)
   =2n\tan u+0.966+\xi(0.966-0.92\lambda).
\]
The last term is nonnegative. For $N=35,36$ use $\pi>3.14159$ and
$\tan u\ge u+u^3/3+2u^5/15$, obtained by integrating
$(\tan u)'=1+\tan^2 u$ successively.
\end{proof}

\begin{corollary}[Bound using individual edge lengths]\label{prop:finite}
For $1\le\lambda\le1.05$ and $\xi=\lambda-1$, assume the hypotheses of Theorem~\ref{thm:finite} and $L\le16.5$.
Use $h_\lambda$ from Lemma~\ref{lem:straight}.
Write $\Delta_1,\Delta_2,\Delta_3$ for the three largest values of
$2h_\lambda(l_i/2)-h_\lambda(l_i)$ on the normalized bond lengths $l_i$. Then
\[
 L+\sum_i h_\lambda(l_i)+\sum_{j=1}^3\Delta_j
 >\lambda(S_0-0.92 \xi).
\]
\end{corollary}
\begin{proof}
By concavity a cut costs at most $2h_\lambda(l/2)-h_\lambda(l)$.
Two changes cannot lie inside the same edge because the
intervening merged arc would sweep at least $\pi$ on one straight
piece. Thus Lemma~\ref{lem:straight} bounds $\lambda Q$ by the
left side. Apply Proposition~\ref{prop:excess}.
\end{proof}

In particular Theorem~\ref{thm:finite} excludes 35 edges with
$L>16.207$ against the benchmark cap $15.925$.

\section{Rounding a hypothetical 36-gon}\label{sec:round}
Return to lengths in \AA{} and the tube diameter $\tau(K)$ of Section~1.
We seek an upper bound on $\Len(K)/\tau(K)$ starting from a feasible
polygon. A long rounding arc saves length, but can bring distant
parts of the curve closer together. The following profile controls
both effects.

The key to controlling distant points is that each rounded point
is a weighted mean of two points on the original edges. We need
only bound the variance of this representation.

\begin{lemma}[Separation of barycentres]\label{lem:variance}
Let $X,Y$ be independent random vectors with finite second moments,
with means $p,q$. If $|X-Y|\ge D$ almost surely, then
\[
 |p-q|^2\ge D^2-\mathbb E|X-p|^2-\mathbb E|Y-q|^2.
\]
\end{lemma}
\begin{proof}
Expand $\mathbb E|X-Y|^2$ about the means. Independence makes the
mixed term vanish, and the left side of the expansion is at least $D^2$.
\end{proof}

\begin{proposition}[Length and tube diameter]\label{prop:rounding}
Write the exterior turns of a feasible 36-gon as $2h_i$ in radians.
There is an isotopic regular $C^{1,1}$ curve $K$ with
\[
 \tau(K)\ge d:=\sqrt{16-2(0.35)^2},\qquad
 \Len(K)\le65.52-\frac{601}{1200}\sum_i(h_i^2+h_i^4/3).
\]
\end{proposition}

\begin{proof}
\emph{The profile.}
Leave straight vertices unchanged. In the plane of a corner of
turn $2h>0$, take the vertex as origin and the incident rays along
$(\pm\cos h,\sin h)$. Replace the graph $z=|x|\tan h$
by $z=G(x)\tan h$ for $|x|\le A$. Use the even function with
$G(0)=0.35$, $a=0.536$, $A=0.864$, $\kappa=3/4$, and
\[
 G'(x)=\begin{cases}
 x/a &0\le x\le a\kappa,\\
 \kappa &a\kappa\le x\le a\kappa+A-a,\\
 1-(A-x)/a &a\kappa+A-a\le x\le A .
 \end{cases}
\]
Integration gives $G(A)=A$, so $G(x)\ge x$ for $0\le x\le A$.
The three parameters control different geometric quantities. The width $A$ keeps the trim
below half the shortest allowed bond. Taking $a>2\tan(\pi/12)$
keeps curvature below $1/2$. With those two choices the slope
$\kappa$ fixes the central height $G(0)=A-a/2-\kappa(A-a)$, which controls
the variance.

The trim on each incident edge is $A\sec h<0.8949$. The new
graph lies inside the triangle formed by the vertex and the two
trim points, since $|x|\le G(x)\le A$. Balls of radius $0.8949$
at the vertices are disjoint by \eqref{eq:B1}, the two-edge
chord bound $2(1.79)\cos(\pi/12)$, and \eqref{eq:B3}. They meet
only incident edges. Indeed each nonincident edge is nonadjacent
to at least one edge supporting the vertex, so its distance from
the vertex is at least $1.79$ by Lemma~\ref{lem:B3-redundant}
and \eqref{eq:B4}. Each graph replacement sweeps across a planar
disk in its own ball and preserves knot type. The graph joins
tangentially, turns monotonically by $2h$, and has curvature
at most $\tan(\pi/12)/a<1/2$ almost everywhere. Its tangent is
Lipschitz in arclength.

\emph{Distant pieces.}
Assign each retained point to its original edge and each rounded
point to both incident edges. Use both edges at joins and straight
vertices. Represent a point $p$ of the new curve as the mean of a
random point $X$ on its assigned edges. For a retained point take
$X=p$. For $p=(x,G(x)\tan h)$ use the two original points
$(\pm G(x),G(x)\tan h)$, with probabilities
$(1\pm x/G(x))/2$. The variance is
$\mathbb E|X-p|^2=G(x)^2-x^2$.
It decreases on the positive half. Indeed $GG'-x\le0$ on the first
interval since $G(a\kappa)<a$, then its derivative is $\kappa^2-1<0$.
Finally $G=x+(A-x)^2/(2a)$ with $3x>A$, again giving $GG'-x\le0$.
The variance is therefore at most $0.35^2$.

If all pairs of edges assigned to $p,q$ have cyclic separation
at least four, choose their representatives $X,Y$ independently.
By \eqref{eq:B4} we have $|X-Y|\ge4$.
Lemma~\ref{lem:variance} gives $|p-q|^2\ge16-2(0.35)^2=d^2$,
so the open normal disks of radius $d/2$ are disjoint.

\emph{Nearby pieces.}
In the remaining case put $r=2$. Two assigned edges have separation $k\le3$. Along the shorter
index window from one edge to the other, include the two end corners.
This consecutive piece of $K$ contains $p,q$ and meets at most $k+2$
rounding arcs, counting partial ones. Its subarc between distinct $p,q$ has
total curvature $\Phi\le5\pi/6$. Orient this arc from $p$ to $q$ and use arclength $\ell$. Write
$T(\ell)$ for its unit tangent, $\sigma(\ell)$ for accumulated curvature and $T_*$ for
the tangent where $\sigma=\Phi/2$. For $\Phi>0$, the tangent angle to $T_*$ is at most
$|\sigma(\ell)-\Phi/2|$. Since $0\le \sigma'\le1/r$ almost everywhere,
\[
 T_*\cdot(q-p)\ge\int\cos(\sigma(\ell)-\Phi/2)\,d\ell
 \ge r\int_0^\Phi\cos(t-\Phi/2)\,dt=2r\sin(\Phi/2).
\]
A common point of the two open normal disks of radius $r$ would give
two endpoint normal vectors whose difference is $q-p$. Each has
absolute projection on $T_*$ less than $r\sin(\Phi/2)$, a contradiction.
For $\Phi=0$ the two normal planes are parallel and distinct.
Thus all open normal disks of radius $d/2<r$ are pairwise disjoint.
The open normal disk bundle of this radius maps continuously and injectively into space and hence
is embedded by invariance of domain.

\emph{Length saved.}
Put $W=1-G'^2$. Direct integration from zero to $A$ gives
\[
 \begin{aligned}
 I_1&=\int W=A-a/3-\kappa^2(A-a)=601/1200,\\
 I_2&=\int W^2=A-7a/15-(2\kappa^2-\kappa^4)(A-a)>0.3486.
 \end{aligned}
\]
The length saved in one corner is
$2\sec h\int_0^A(1-\sqrt{1-W\sin^2h})\,dx$.
Using $1-\sqrt{1-t}\ge t/2+t^2/8$ for $0\le t\le1$, we obtain a saving of at least
\[
 I_1\sec h\sin^2h+(I_2/4)\sec h\sin^4h\ \ge\ I_1(h^2+h^4/3).
\]
Indeed $\sec h-\cos h\ge h^2+h^4/6$ by the degree-four upper
bound for cosine and its reciprocal lower bound
$1+h^2/2+5h^4/24$ (multiply the two polynomials).
Also $\sin^2h\ge h^2-h^4/3\ge0.976h^2$, and $0.976I_2>2I_1/3$.

Summing the savings and using $\Len(P)\le36(1.82)$ proves the claim.
\end{proof}

\begin{corollary}[Smooth threshold]\label{cor:threshold}
A feasible 36-gon would yield a regular $C^{1,1}$ trefoil
with $\Len(K)/\tau(K)<16.3671$.
\end{corollary}
\begin{proof}
By F\'ary--Milnor \cite[Corollary~4.6]{Milnor1950}, the total turn
of the polygon exceeds $4\pi$. Thus the mean of the 36 half-turns
exceeds $\pi/18$. Apply Jensen's inequality to the increasing convex
function $u^2+u^4/3$ for $u\ge0$ in the preceding rounding estimate.
The isotopic curve has length in \AA{} bounded above by
\[
 65.52-36\frac{601}{1200}
 \left[(\pi/18)^2+\tfrac13(\pi/18)^4\right]
 <64.9652<16.3671(3.969256).
\]
The comparisons use $\pi/18>0.1745327$ and
$3.969256^2<15.755=d^2$. Thus the rounded trefoil has the asserted ratio.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:conditional}]
The assumed smooth lower bound contradicts Corollary~\ref{cor:threshold}
if a feasible 36-gon exists. Theorem~\ref{thm:main} then leaves only 37.
\end{proof}

\section{An exact 37-vertex witness}\label{sec:witness}

The nearly equilateral rational polygon has exact decimal coordinates $v_i=10^{-12}X_i$~\AA{} with
$X_i\in\mathbb Z^3$, reproduced in Appendix~\ref{app:coordinates} and
\texttt{trefoil37\_coordinates.csv}. Table~\ref{tab:margins} gives metric
margins; Table~\ref{tab:certificate-counts} gives check counts. All feasibility
decisions use exact inputs and predicates.

\begin{table}[H]
\centering
\small
\caption{Metric margins from the exact coordinate checks, rounded for display.
Lengths are in \AA{} and angles in degrees; positive slack is toward feasibility.
We include the separation-3 segment minimum for comparison.
Condition \eqref{eq:B4} starts at separation 4.}\label{tab:margins}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrr@{}}
\toprule
Quantity & Requirement & Achieved & Slack \\
\midrule
Bond length, minimum & $\ge1.79$ & 1.818209 & +0.028209 \\
Bond length, maximum & $\le1.82$ & 1.818209 & +0.001791 \\
Internal angle, minimum & $\ge150$ & 150.015112 & +0.015112 \\
Vertex distance, $\mathrm{sep}\ge3$ & $\ge4$ & 4.102777 & +0.102777 \\
Segment distance, $\mathrm{sep}\ge4$ & $\ge4$ & 4.003936 & +0.003936 \\
Segment distance, $\mathrm{sep}=3$ & --- & 3.512634 & --- \\
Crossing-height gap & $>0$ & 4.277045 & --- \\
Total polygon length & --- & 67.273731 & --- \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{output/figures/trefoil37_overview.png}
\caption{The exact 37-vertex witness, rendered from the coordinate CSV.
Left: its spatial geometry with equal axis scales.  Right: its own
$xy$-projection, the diagram used in Corollary~\ref{cor:upper}.  Arrows follow
increasing vertex index from $v_0$; crossings are labelled as in
\eqref{eq:gauss37}, with the certified over- and under-strands.
The diagram illustrates the exact predicates; the rendering itself is not a
certificate.}\label{fig:witness}

\end{figure}

Appendix~\ref{app:metric-predicates} proves the short-separation clearance
bounds and gives the exact integer predicates for lengths, angles, and
vertex distances.  For each required edge pair it also gives rational
convexity conditions that certify clearance over both whole segments.

\begin{proposition}[Metric feasibility]\label{prop:metric}
The coordinate list satisfies \eqref{eq:B1}--\eqref{eq:B4} exactly.
\end{proposition}

\begin{proof}
Conditions \eqref{eq:B1}--\eqref{eq:B3} are the integer comparisons in
Appendix~\ref{app:metric-predicates}, evaluated at all 37 edges, all 37 vertices,
and all $\sepcyc\ge3$ vertex pairs.
Condition \eqref{eq:B4} holds for each of the 555 edge pairs of
cyclic separation at least four by a rational witness satisfying
\eqref{eq:witness}, which suffices by Lemma~\ref{lem:witness}.  Two independent
programs check each predicate in exact arithmetic
(Section~\ref{sec:certificates}).
\end{proof}

\subsection{The polygon's own three-crossing diagram}\label{sec:direct}

In the $xy$-projection, exactly three of the 629 nonadjacent edge pairs cross
properly: $(0,20)$, $(8,25)$, and $(13,32)$. Exact rational parameters and
height comparisons determine their over/under order. Ordering the six events
along the oriented polygon gives
\begin{equation}\label{eq:gauss37}
 \mathrm{U}1^-\,\mathrm{O}2^-\,\mathrm{U}3^-\,
 \mathrm{O}1^-\,\mathrm{U}2^-\,\mathrm{O}3^- ,
\end{equation}
a signed Gauss word of one handedness of the trefoil.  The Fox-colouring matrix
is a function of that ordered event list; reading arc indices off the
under-crossing order gives
$\left(\begin{smallmatrix}-1&2&-1\\2&-1&-1\\-1&-1&2\end{smallmatrix}\right)$,
all of whose first minors have absolute determinant $3$.

\begin{proposition}[Direct diagram]\label{prop:direct}
The $xy$-projection of the 37-cycle is a regular three-crossing diagram with
signed Gauss word \eqref{eq:gauss37} and Fox determinant three.
\end{proposition}

\begin{proof}
For each of the 629 nonadjacent pairs we check that all four
orientation determinants are nonzero. The three crossing points
are distinct, as are the six crossing parameters. These checks
establish regularity. We then compare heights, order the events
and compute the nine minors. Both \texttt{verify\_direct\_projection.py}
and the C++ verifier carry out these steps independently using exact
integer and rational arithmetic (Section~\ref{sec:certificates}).
\end{proof}

\begin{corollary}[Upper bound]\label{cor:upper}
The coordinate polygon is a trefoil satisfying $\model$, so $\Nstar\le37$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:metric} gives metric feasibility. In the diagram
of Proposition~\ref{prop:direct}, the vector $(0,1,2)$ lies in the
kernel of the displayed matrix modulo three. This nonconstant Fox
colouring rules out the unknot. The only nontrivial knot with a
three-crossing diagram is the trefoil, up to mirror image.
\end{proof}

Together with Corollary~\ref{cor:exclude35} this proves the
benchmark window directly. We next prove the full parameter statement.

\subsection{Closing an equilateral polygon}\label{sec:equal}

\begin{lemma}[Exact margins of the rational polygon]\label{lem:equilateral-input}
Let $l_0=1.818208938428$~\AA. Every bond length differs from $l_0$
by less than $10^{-12}$~\AA, and every exterior turn has cosine
greater than $0.866157$. Both nonlocal clearances exceed $4.00393$~\AA.
\end{lemma}
\begin{proof}
With $S=10^{12}$ and $U_i=X_{i+1}-X_i$, the two verifiers check
\[
 (Sl_0-1)^2<|U_i|^2<(Sl_0+1)^2,\quad U_i\cdot U_{i+1}>0,
 \quad 10^{12}(U_i\cdot U_{i+1})^2>866157^2|U_i|^2|U_{i+1}|^2 .
\]
For the last assertion use the same vertex and convexity predicates
as in Proposition~\ref{prop:metric}, with the square of $4.00393S$ increased by one in grid units.
These tests use the exact decimals. The rational polygon
has unequal squared bond lengths, as seen by comparing the first two.
\end{proof}

\begin{proposition}[Equilateral realization]\label{prop:equal}
There is an equilateral trefoil of side $l_0$ with turns less than
$29.985^\circ$ and both nonlocal clearances greater than $4.0039$~\AA.
\end{proposition}
\begin{proof}
Use \AA{} throughout. By F\'ary--Milnor some turn is at least
$19^\circ$, since $37(19^\circ)<720^\circ$.
Select that corner and call its successive unit directions $u,v$.
Start at the vertex just after it, and follow the other 35 bonds
in their original directions, each rescaled to length $l_0$.
Every vertex reached moves by less than $35\cdot10^{-12}$.
The vector $w$ needed to close this chain differs from
$w_0=l_0(u+v)$ by less than $\Delta_{\mathrm{cl}}=4\cdot10^{-11}$, by summing
the changes of all 37 bonds.

For a vector $w$ write $b(w)=\sqrt{l_0^2-|w|^2/4}$. The turn lies
between $19^\circ$ and $30^\circ$, so $3.5<|w_0|<3.6$ and
$b(w_0)>0.29$ by the half-angle formulas.
Indeed $l_0\sin(9.5^\circ)>0.299$ and $2l_0\cos(9.5^\circ)<3.588$
by the cubic sine lower and quartic cosine upper polynomials.
Since $|w|<3.588+\Delta_{\mathrm{cl}}$, we have $b(w)>0.29$ and
\[
 |b(w)-b(w_0)|\le
 \frac{(|w|+|w_0|)\Delta_{\mathrm{cl}}}{4(b(w)+b(w_0))}<4\Delta_{\mathrm{cl}}.
\]
Let $\mathbf{n}_0=(u-v)/|u-v|$, perpendicular to $w_0$. Project it onto
$w^\perp$ and normalize to get $\mathbf{n}$. The projection changes it by
at most $\Delta_{\mathrm{cl}}/|w|$, and normalization costs at most that much
again. Hence $|\mathbf{n}-\mathbf{n}_0|<\Delta_{\mathrm{cl}}$.
From the last vertex of the chain take the two vectors
\[
 w/2+b(w)\mathbf{n},\qquad w/2-b(w)\mathbf{n} .
\]
Both have length $l_0$ and their sum closes the polygon. The first
differs from $l_0u=w_0/2+b(w_0)\mathbf{n}_0$ by less than $7\Delta_{\mathrm{cl}}$.
Including the shift of its starting point and the original bond
rescaling, all vertex displacements are below $10^{-8}$.

Interpolate the vertices linearly. Every point on a segment moves
by at most $10^{-8}$, so both nonlocal clearances stay above
$4.0039$. Bond lengths stay in \eqref{eq:B1}. A unit direction
changes by at most $4\cdot10^{-8}/1.79$, by the triangle inequality
before and after normalization. Thus the cosine of any turn changes
by less than $5\cdot10^{-8}$. Since $\cos(29.985^\circ)<0.8661565$
(use $\pi>3.14159$ and the degree-eight cosine upper polynomial),
all turns stay below $29.985^\circ$. Lemma~\ref{lem:B3-redundant}
keeps the entire interpolation embedded, giving an isotopy of
polygons and preserving the trefoil type.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Scale Proposition~\ref{prop:equal} by $E/l_0$. Both clearances
exceed one because $4.0039(0.45411)>l_0$. This gives the upper
bound even for a singleton interval of allowed lengths.
For the lower bound we use only the turn cap of $30^\circ$ and
clearance at edge separation four.
In clearance units the edge cap is at most $E_0=0.46353$.
If $N\le35$, then $L\le35E_0<16.5$. Use $h_\lambda$ from Corollary~\ref{prop:finite} at $\lambda=1.045$. Then
$h_\lambda(E_0)<0.012616$ and $h_\lambda(E_0/2)<0.009355$, by
$0.212132<\sqrt{0.045}<0.212133$ and the upper arctangent polynomial
through degree nine, factoring out the argument and using its
exact square before rounding. The cut increment increases with length by
concavity. The individual bond bound gives
\[
 16.6850<1.045(S_0-0.92(0.045))<
 35E_0+32(0.012616)+6(0.009355)<16.6834 ,
\]
where the first comparison uses $\pi>3.14159$.
This contradiction excludes every $N\le35$.
\end{proof}

\subsection{Certificates and independent replay}\label{sec:certificates}

The accompanying \texttt{verify\_metric.py} and
\texttt{verify\_direct\_projection.py}, together with an independent C++17
implementation, recompute the metric predicates, projection regularity,
crossings, signed Gauss word, and Fox minors from
\texttt{trefoil37\_coordinates.csv}. The two implementations share no code.
Coordinates and benchmark constants are exact rational inputs; all feasibility
decisions use integer or rational comparisons. Rounded table values are
computed only after these checks pass.

\begin{table}[ht]
\centering
\small
\caption{Finite certificate inventory, generated from the checked reports.
Every topology check uses the original polygon directly.}\label{tab:certificate-counts}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lr@{}}
\toprule
Checked object & Count \\
\midrule
Coordinates / bonds / angles & 37 \\
Nonadjacent edge pairs & 629 \\
Required clearance witnesses & 555 \\
Projected crossings & 3 \\
Crossing events & 6 \\
Fox first minors & 9 \\
\bottomrule
\end{tabular}
\end{table}

The regularity checks include noncrossing pairs. At separation two the
orientation tests also exclude collapsed edges and
collinear consecutive projected vertices. For spatial clearance, the rational
conditions \eqref{eq:witness} prove the bound over each entire parameter square.
Negative controls include corrupted coordinates, incorrect vertex indices,
truncated input and a flattened polygon. A separate test of \eqref{eq:witness}
uses two segments whose endpoints all clear the threshold while their
interior minimum lies one grid step below, at or one grid step above it.

These exact computer-assisted certificates rely on the predicate
implementations and the ordinary theorem that a nontrivial
knot with a regular diagram of at most three crossings is a trefoil.
Corollary~\ref{cor:exclude35} proves the integer lower bound
analytically. The rational tests in \texttt{test\_exact\_intervals.py}
check the radius and angle estimates, the localization and final excess
comparisons, the finite-edge bounds, the clearance range and the
rounding threshold.

\section{Open questions}\label{sec:open}
The proof uses the turn bound to obtain local control, then uses
the number of edges and the separation between arcs to estimate
length. Each step suggests a question.

\begin{enumerate}
\item \emph{What is the optimal universal constant?}
What is the infimum of $L$ under the hypotheses of
Theorem~\ref{thm:universal}? The two marks force an excess of
$0.300$ over $5\pi$. Other pairs of points must also stay apart.
How much do these simultaneous constraints add?

\item \emph{What is the best correction for a fixed number of edges?}
The bound in Theorem~\ref{thm:finite} exceeds $S_0$ by
$(S_0-0.966)^3/(12n^2)+O(n^{-4})$. Does the optimal bound at
fixed $N$ approach the optimal universal constant at this rate?

\item \emph{How much turning can the argument tolerate?}
Can one relax $(m-1)\theta_{\max}\le\pi/2$ and still obtain
the clearance-ball conclusion of Lemma~\ref{lem:clearance-ball},
or the same length bound by another argument?

\item \emph{Is there a feasible 36-gon?}
The normalized length cap is $36(1.82/4)=16.38$.
Theorem~\ref{thm:finite} gives $L>16.197$.
Lemma~\ref{lem:placement} applies throughout this range. Can the two
first essential arcs, taken from opposite ends of $cb$, force enough
additional length to exceed the cap? Corollary~\ref{cor:conditional}
gives a separate route through smooth ropelength.
\end{enumerate}

\begin{remark}[Metric-only obstruction]\label{rem:metric-only-35}
For $N=35,36$ the unknotted planar regular
$N$-gon of side $0.451$ satisfies all metric tests, since its minimum
required vertex and segment distances are both
$0.451\sin(3\pi/N)/\sin(\pi/N)>1$ by projection onto the chord
between nearest endpoints.
\end{remark}

\appendix

\section{Metric clearance and exact predicates}\label{app:metric-predicates}

\begin{lemma}[Short-separation clearance and redundancy]\label{lem:B3-redundant}
Assume \eqref{eq:B1} and \eqref{eq:B2}.  Consecutive edges meet only at their
shared vertex and, for every $i$,
\[
 \dist(e_i,e_{i+2})\ge \ell_{i+1}\ge1.79,
 \qquad
 \dist(e_i,e_{i+3})\ge2(1.79)\cos(\pi/12)>3.458,
\]
where $\ell_i=\lVert v_{i+1}-v_i\rVert$.  Consequently
\eqref{eq:B1}, \eqref{eq:B2}, and \eqref{eq:B4} force the polygon to be
embedded and imply \eqref{eq:B3}.
\end{lemma}

\begin{proof}
Put $u_i=(v_{i+1}-v_i)/\lVert v_{i+1}-v_i\rVert$ and
$\ell_i=\lVert v_{i+1}-v_i\rVert$.  By \eqref{eq:B2} consecutive directions differ
by at most $30^\circ$.  They are not antiparallel, so consecutive edges meet
only at their common endpoint.  For edges at separation two, project onto
$u_{i+1}$.  This linear functional is maximized on $e_i$ at $v_{i+1}$ and
minimized on $e_{i+2}$ at $v_{i+2}$, giving
$\dist(e_i,e_{i+2})\ge \ell_{i+1}$.  For separation three, let $w$ be the unit
bisector of $u_{i+1}$ and $u_{i+2}$.  Projection onto $w$ is maximized on
$e_i$ at $v_{i+1}$ and minimized on $e_{i+3}$ at $v_{i+3}$ because both
$u_i\mathbin{\cdot}w$ and $u_{i+3}\mathbin{\cdot}w$ are positive (the
corresponding angles are at most $45^\circ$), while
\[
 (v_{i+3}-v_{i+1})\mathbin{\cdot}w
 =(\ell_{i+1}+\ell_{i+2})\cos\!\left(\frac{\angle(u_{i+1},u_{i+2})}{2}\right)
 \ge2(1.79)\cos(\pi/12).
\]
Together with \eqref{eq:B4}, these estimates cover every pair of
nonadjacent edges and prove embeddedness.

For vertices at cyclic separation three, project the
three-edge arc from $v_i$ to $v_{i+3}$ onto its middle direction:
\begin{align*}
 (v_{i+3}-v_i)\mathbin{\cdot}u_{i+1}
 &=\ell_i\,u_i\mathbin{\cdot}u_{i+1}+\ell_{i+1}
   +\ell_{i+2}\,u_{i+2}\mathbin{\cdot}u_{i+1}
 \ \ge\ 1.79\{1+2\cos(\pi/6)\}>4,
\end{align*}
so $\lVert v_{i+3}-v_i\rVert>4$. For $\sepcyc(i,j;N)\ge4$, write
$j=i+k$ with $4\le k\le N/2$ and take
$e_{i-1}\ni v_i$ and $e_{j-1}=e_{i+k-1}\ni v_j$; their cyclic separation is
$\min\{k,N-k\}\ge4$, so \eqref{eq:B4} gives
$\lVert v_i-v_j\rVert\ge\dist(e_{i-1},e_{j-1})\ge4$.
\end{proof}

\paragraph{Exact predicates.}
Let $S=10^{12}$.  For each edge vector $U_i=X_{i+1}-X_i$, condition
\eqref{eq:B1} is the pair of integer inequalities
$(1.79S)^2\le U_i\cdot U_i\le(1.82S)^2$.  For the angle at $X_i$, put
$A=X_{i-1}-X_i$ and $B=X_{i+1}-X_i$; since the target angle is obtuse,
\[
 \beta_i\ge150^\circ
 \iff
 A\cdot B<0 \ \text{ and } \ 4(A\cdot B)^2\ge3(A\cdot A)(B\cdot B),
\]
so no trigonometric approximation is needed, and vertex clearance is an integer
comparison of squared norms with $(4S)^2$.

To certify \eqref{eq:B4} over whole segments, use convexity. For two segments $p(s)=a+s(b-a)$ and
$q(t)=c+t(d-c)$ write
\[
 F(s,t)=\lVert p(s)-q(t)\rVert^2
  =\alpha s^2+\gamma t^2-2\beta st+2\alpha_1 s-2\gamma_1 t+\omega ,
\]
with $\alpha=\lVert u\rVert^2$, $\beta=u\cdot v$, $\gamma=\lVert v\rVert^2$ for
$u=b-a$, $v=d-c$, and $\alpha_1=u\cdot(a-c)$,
$\gamma_1=v\cdot(a-c)$, $\omega=\lVert a-c\rVert^2$.

\begin{lemma}[Clearance witness]\label{lem:witness}
Let $(s_0,t_0)\in[0,1]^2$ be rational, let $g=\nabla F(s_0,t_0)$, and suppose
\begin{equation}\label{eq:witness}
 \alpha,\gamma\ge0,\quad \alpha\gamma-\beta^2\ge0,\quad
 -s_0g_1\ge0,\quad (1-s_0)g_1\ge0,\quad
 -t_0g_2\ge0,\quad (1-t_0)g_2\ge0,
\end{equation}
and $F(s_0,t_0)\ge D^2$.  Then $\dist(e_i,e_j)\ge D$.
\end{lemma}

\begin{proof}
The first three conditions make $F$ convex, so
$F(s,t)\ge F(s_0,t_0)+g_1(s-s_0)+g_2(t-t_0)$.
Each affine correction is nonnegative on $[0,1]$ because the corresponding
two sign conditions check its endpoints. Thus $F\ge F(s_0,t_0)\ge D^2$
on the whole square.
\end{proof}

The verifiers check such a rational witness for every one of the 555 required
edge pairs. A candidate failing \eqref{eq:witness} is rejected; a passing
candidate proves the bound independently of how it was found.

\section{Exact coordinate list}\label{app:coordinates}

Each displayed decimal is exact with denominator $10^{12}$ after trailing zeros
are restored. Lengths are in \AA.

\begin{center}
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}r r r r@{\quad}r r r r@{}}
\toprule
$i$ & $x_i$ & $y_i$ & $z_i$ & $i$ & $x_i$ & $y_i$ & $z_i$ \\
\midrule
0 & -0.915753123866 & -3.203674365255 & -1.997315710451 & 19 & -2.480105038541 & -5.066196665349 & 1.781659421005 \\
1 & 0.600663674682 & -4.128845905247 & -2.385157763934 & 20 & -0.731616633929 & -4.667271364761 & 2.080876143911 \\
2 & 2.367223214155 & -4.543663859451 & -2.270802168753 & 21 & 0.765594754327 & -3.638979586859 & 1.998064175223 \\
3 & 4.063724651484 & -4.341904273858 & -1.648660957660 & 22 & 1.729469779396 & -2.246134588547 & 1.337147016643 \\
4 & 5.356806554851 & -3.554919758327 & -0.641447818706 & 23 & 2.104239270187 & -1.092301232313 & -0.017142523520 \\
5 & 5.997619904622 & -2.339118818981 & 0.548959704128 & 24 & 2.814805563463 & -0.112775375451 & -1.374164403365 \\
6 & 5.910095599827 & -0.835472520816 & 1.567424750100 & 25 & 3.390756979402 & 1.481439563951 & -2.031920009382 \\
7 & 5.106924808660 & 0.663859207514 & 2.209923615794 & 26 & 3.369126892043 & 3.298154717586 & -2.102361003501 \\
8 & 3.752703789389 & 1.869028078192 & 2.349699035278 & 27 & 2.693131481587 & 4.955616407354 & -1.783402235357 \\
9 & 2.118613263837 & 2.579277111546 & 1.987513711583 & 28 & 1.459671286011 & 6.112001142388 & -1.114646648995 \\
10 & 0.552442054465 & 2.548420464173 & 1.064453933439 & 29 & -0.058577209291 & 6.573778000613 & -0.227196716040 \\
11 & -0.343783481531 & 2.428775812605 & -0.512996125917 & 30 & -1.570230998436 & 6.210352861947 & 0.715516779211 \\
12 & -1.764522197489 & 2.456889660490 & -1.647277773620 & 31 & -2.779912818224 & 5.134760072422 & 1.543558921723 \\
13 & -3.418578112008 & 1.863956916380 & -2.114625113813 & 32 & -3.425098451014 & 3.524814168421 & 2.089171814909 \\
14 & -4.880099200976 & 0.786380932686 & -2.021513086405 & 33 & -3.464176574847 & 1.708854290192 & 2.170697054434 \\
15 & -5.818441145638 & -0.671389285687 & -1.473512968618 & 34 & -3.003333908792 & 0.018087478971 & 1.686119536389 \\
16 & -5.991369974515 & -2.285159611510 & -0.653924840705 & 35 & -2.177427635339 & -1.120025454468 & 0.533530484736 \\
17 & -5.406679766985 & -3.736788284838 & 0.271707537602 & 36 & -1.779833110262 & -1.911284688881 & -1.054459175610 \\
18 & -4.144074140705 & -4.718541246834 & 1.136503408244 &  &  &  &  \\
\bottomrule
\end{tabular}
\normalsize
\end{center}

\section*{Declarations}
\subsection*{Use of artificial intelligence}
During preparation of this work, the author used Fable (Claude Code),
Sol (ChatGPT) and Astra (OpenAI Codex) to assist with exploration,
manuscript revision and verification code. After using these tools, the
author reviewed and edited the content as needed and takes full
responsibility for the content of the publication.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The verification files accompany this paper in \path{verification.tar.gz}.
In the extracted directory \path{verification/molecular_knot_size/},
run the following commands with uv, a C++17 compiler and Boost headers.
The Python checks use only the standard library.
{\footnotesize
\begin{verbatim}
uv run --frozen --no-dev python verify_metric.py trefoil37_coordinates.csv
uv run --frozen --no-dev python verify_direct_projection.py trefoil37_coordinates.csv
uv run --frozen --no-dev python verify_dds_constant.py
uv run --frozen --no-dev python test_exact_intervals.py
bash cpp/run_cpp_audit.sh
\end{verbatim}
}
Set \texttt{CXX} to select the compiler and \texttt{BOOST\_INCLUDE\_DIR}
to the directory containing \path{boost/} if the headers are outside
the compiler's search path.
Appendix~\ref{app:coordinates} supplies the exact input and
Appendix~\ref{app:metric-predicates} gives the clearance predicates.
The SHA-256 digest of the original CSV bytes is
\par\noindent{\small\texttt{a93e5dce3080e0bffbe15419b8c32692479f97a396476144ff510b9730826294}}\par
The smooth and polygonal length inequalities have analytical proofs.
The equilateral construction uses the exact checks of
Lemma~\ref{lem:equilateral-input} followed by the geometric correction
of Proposition~\ref{prop:equal}.

{\footnotesize
\ifdefined\florilegiumtextend
\renewenvironment{thebibliography}[1]{\par\noindent{\large\bfseries References}\par}{}
\fi

}

\end{document}